\documentclass[11pt,a4paper]{article}
\usepackage[margin=21mm]{geometry}
\usepackage{amsmath,amssymb,graphicx,array,calc,booktabs,longtable,xcolor,hyperref}
\definecolor{ink}{RGB}{17,71,115}
\hypersetup{colorlinks=true,allcolors=ink,pdfauthor={Idris Ali Shaik}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newsavebox{\mathbox}
\newcommand{\fitmath}[1]{\sbox{\mathbox}{$\displaystyle #1$}\ifdim\wd\mathbox>\linewidth\resizebox{\linewidth}{!}{\usebox{\mathbox}}\else\usebox{\mathbox}\fi}
\begin{document}
\begin{center}{\Large\bfseries The minimum number of shifts of size at most $D$ covering a fixed proportion of primes in $(X,X+X^\theta]$ is of order $\log X/\log\log(D/\log X)$\par}\medskip Idris Ali Shaik\par\small

Independent researcher (unaffiliated) · shaikidris@apache.org · \href{https://orcid.org/0009-0009-9699-9712}{ORCID 0009-0009-9699-9712}

18 December 2026\end{center}\textbf{Abstract.} How many shifts send a fixed fraction of the primes of a prescribed interval to other primes in the same interval? What changes when the missed fraction tends to zero or every prime must be covered? Write \(L=\log X\) and take \((X,X+X^\theta]\) for fixed \(1/2<\theta\le1\). To give each of a fixed fraction of its primes \(t\) distinct partners at distance at most \(D\) requires and suffices to use a list of order \(tL/\log\log(D/(tL))\), whenever \(D\le X^\theta\) and \(D/(tL)\to\infty\). This estimate holds unconditionally for \(\theta>0.520\) and throughout \(\theta>1/2\) given \(\gg_\theta X^\theta/L\) primes in the block. For \(7/12<\theta\le1\) and \(D\le X\) with \(D/L\to\infty\), there exists a list of at most \(B(X)\) shifts covering a fraction tending to one if and only if \(B(X)\log\log(D/L)/L\to\infty\). A radius bounded by a fixed multiple of \(L\) leaves a positive missed fraction even when every shift is allowed. On the three-quarter block, a single random list of primorial multiples gives a Poisson law for the number of partners per prime, with relative estimates even for a vanishing missed fraction. Under Dirichlet GRH, at the constructed radius \(R=X^{1/2+o(1)}\), the minimum for one partner at every prime lies between \((2\theta-1-o(1))L/\log L\) and \((e^{-\gamma}+o(1))L^2/\log L\). For \(\theta>7/12\) the minimum divided by \(L/\log L\) tends to infinity. Its order remains open. Nested primorial moduli improve the second term at a fixed radius, and the shifts can all be chosen congruent to \(2\) modulo \(4\). Requiring \(\lfloor L\rfloor\) distinct partners for every prime gives matching upper and lower orders \(L^2/\log L\). Unconditionally, for \(17/30<\theta\le1\) the complete one-partner cover uses at most \(((17/15)e^{-\gamma}+o(1))L^2/\log L\) shifts of magnitude at most \(X^{17/30+o(1)}\).



Let \(I=(X,X+Y]\), \(Y=X^\theta\), and let \(P\) be the set of primes in \(I\). A shift \(h\) covers \(p\in P\) when \(p+h\) is prime. For \(0<c\le1\), write \(K^*(I;D,c)\) for the least size of a set of nonzero integers \(h\), with \(|h|\le D\), covering at least \(c|P|\) primes. Each sign counts separately. The list is chosen once for the block and may depend on \(X\). The definition allows targets outside \(I\). The constructions below cover their sources with targets inside \(I\). All logarithms are natural and \(\gamma\) is Euler\textquotesingle s constant.

\protect\phantomsection\label{theorem-5-the-number-of-shifts-for-a-fixed-fraction}{}

\section*{Theorem 1. The number of shifts for a fixed fraction}\label{theorem-1-the-number-of-shifts-for-a-fixed-fraction}

Fix \(0<c<1\) and \(1/2<\theta\le1\). Assume \(|P|\gg_\theta Y/L\). This lower bound holds unconditionally for \(\theta>0.520\) and under the Riemann hypothesis throughout \(\theta>1/2\). Let \(D=D(X)\le Y\) satisfy \(D/L\to\infty\). On the block starting at each sufficiently large real \(X\), \[
K^*(I;D,c)\asymp_{\theta,c}\frac{L}{\log\log(D/L)}.                 \tag{1.1}
\] The same order holds with in-block targets required. Suppose \(|P|\ge(\lambda+o(1))Y/L\) with fixed \(\lambda>0\). The upper coefficient multiplying \(L/\log\log(D/L)\) for signed shifts with in-block targets is at most \(e^{-\gamma}\Phi(c)/\lambda+o(1)\), where \[\fitmath{\Phi(c)=
\begin{cases}
-\log(1-c),&0<c\le 1-e^{-1},\\
1/(e(1-c)),&1-e^{-1}\le c<1 .
\end{cases}}\] Using positive shifts alone gives upper coefficient \(e^{-\gamma}c/(\lambda(1-c))+o(1)\). In particular one may take \(\lambda=1\) when \(|P|\sim Y/L\). For example, when \(D=L^B\) with fixed \(B>1\), the order is \(L/\log\log L\). At \(D=X^\beta\) with fixed \(0<\beta\le\theta\), it is \(L/\log L\). At the smaller radius \(D=L(\log L)^2\) the denominator in (1.1) is \(\log(2\log\log L)\). The double logarithm comes from taking shifts divisible by every prime up to \(z\sim\tfrac12\log(D/L)\). Their common modulus \(W\) has \(W/\varphi(W)\sim e^\gamma\log z\) by Mertens' product formula.

\protect\phantomsection\label{several-partners-fixed-fraction}{}

\textbf{Corollary (several partners for a fixed fraction).} Write \(K_t(I;D,c)\) for the minimum size of a common list giving at least \(t\) distinct prime targets in \(I\) to each of at least \(c|P|\) sources. Under the prime-count hypothesis of Theorem 1, for any integer function \(t=t(X)\ge1\) and \(D\le Y\) with \(D/(tL)\to\infty\), \[
K_t(I;D,c)\asymp_{\theta,c}\frac{tL}{\log\log(D/(tL))}.             \tag{1.2}
\] The lower bound also allows external targets. If \(D=o(tL)\), even the list of all shifts of radius \(D\) gives \(t\) partners to only \(o(|P|)\) sources. \hyperref[proof-several-partners-fixed-fraction]{Proof}

The proof of (1.1) uses only \(|P|\gg_\theta Y/L\). At \(\theta=21/40\) this follows from Baker, Harman and Pintz, and longer blocks can be subdivided. For \(0.520<\theta<21/40\), choose a sufficiently small fixed \(\varepsilon_0\in(0,\theta-0.520)\) in Theorem 2 of Li\textquotesingle s \emph{The number of primes in short intervals and numerical calculations for Harman\textquotesingle s sieve} and put \(\beta=0.520+\varepsilon_0\). Take disjoint blocks of integer length \(H=\lceil(2X+1)^\beta\rceil\) starting at \(\lceil X\rceil\). Each full block with right endpoint \(m\) contains \((m-m^\beta,m]\). Li\textquotesingle s lower bound at base exponent \(0.520\) counts \(\gg X^\beta/L\) primes there. There are \(\asymp Y/H\) full blocks since \(\beta<\theta\), giving \(|P|\gg_\theta Y/L\) for every real start \(X\). Under RH, the prime number theorem with error \(O(\sqrt X\log^2 X)\) supplies the same lower bound throughout \(\theta>1/2\). \hyperref[s-bhp]{Baker--Harman--Pintz, p. 562} · \hyperref[s-li]{Li, Theorem 2}

The lower coefficient multiplying \(tL/\log\log(D/(tL))\) in (1.2) is at least \(s_\theta c/(2e^\gamma)-o(1)\) unconditionally, where \(s_\theta=\theta-1/2\) for \(3/5<\theta\le1\) and \(s_\theta=\theta-11/20\) for \(7/12<\theta\le3/5\). Under Dirichlet GRH the coefficient \((\theta-1/2)c/(2e^\gamma)-o(1)\) holds throughout \(1/2<\theta\le1\). \hyperref[lower-coefficient]{Proof of the coefficient}

\protect\phantomsection\label{theorem-7-covering-every-prime-in-a-prescribed-short-block}{}

\section*{Theorem 2. Covering every prime in a prescribed short block}\label{theorem-2-covering-every-prime-in-a-prescribed-short-block}

Assume the generalized Riemann hypothesis for Dirichlet \(L\)-functions. Let \(W\) be the largest primorial at most \(\exp(L/\log L)\) and put \(m=\lceil\sqrt X\,L^2\rceil\), \(R=mW\).

\textbf{(a)} Fix \(1/2<\theta\le1\). For every sufficiently large real \(X\), there is a set \(\mathcal H\) of distinct nonzero signed shifts such that every prime \(p\in I=(X,X+X^\theta]\) has \(p+h\) prime and in \(I\) for some \(h\in\mathcal H\), with \[
|\mathcal H|\le(e^{-\gamma}+o(1))\frac{L^2}{\log L},
\qquad \max_{h\in\mathcal H}|h|\le R=X^{1/2+o(1)}.                 \tag{2.1}
\] \textbf{(b)} With the same \(R,W\), for each \(R\le Y\le X\) there is a list satisfying (2.1) that sends every integer \(n\in(X,X+Y]\) coprime to \(W\) to a prime \(q\ne n\) in that block. Different sources may use the same target. The list may depend on \(Y\) and the size bound is uniform in \(Y\). The analytic input is uniform over all reduced classes modulo \(W\). Alpöge announced a Lean proof of the Riemann hypothesis and its Dirichlet analogue. Sutherland records checks for zeta and for primitive Dirichlet characters. We retain Dirichlet GRH as a hypothesis. \hyperref[s-alpoge]{Alpöge} · \hyperref[s-sutherland]{Sutherland, items 1 and 5}

\textbf{Corollary (second-order upper bound).} Assume Dirichlet GRH, fix \(1/2<\theta\le1\), and put \(A=\log L\). Every sufficiently large block \(I=(X,X+X^\theta]\) admits an in-block cover with \[
|\mathcal H|\le e^{-\gamma}\left(\frac{L^2}{A}
       +\frac{L^2}{A^2}(\log A+1+\log 2)\right)
       +o\!\left(\frac{L^2}{A^2}\right).                         \tag{2.2}
\] Here \(R=mW\) with \(u>0\) determined by \(u e^u=L/(2e)\), \(W\) the largest primorial at most \(\exp(L/(2u))\), and \(m=\lceil\sqrt X\,L^2A^3\varphi(W)/W\rceil\). Thus \(\log R=L/2+L/(2u)+O(A)\). \hyperref[boundary-refinement]{Proof of (2.2)}

\textbf{Corollary (nested primorials).} Under Dirichlet GRH, at the identical radius used for (2.2), the coefficient \(\log A+1+\log 2\) in its second term can be replaced by \(\log A+\log 2\). More generally, for any \(F=F(X)\to\infty\) with \(F\le A^{3/2}\), there is a common list with \[
\max |h|\le \sqrt X\,\exp(L/F+O(A)),\qquad
|\mathcal H|\le e^{-\gamma}\frac{L^2}{A-\log F}
                        +o(L^2/A^2).                                 \tag{2.4}
\] The error is along the chosen \(F\). For instance, \(F=\log A\) gives a second term \(e^{-\gamma}L^2\log\log A/A^2\) at the displayed radius. All shifts may be required to satisfy \(h\equiv2\pmod4\). Each prime source then reaches a prime in the other odd class modulo four. The bounds also hold with \(\lfloor L/A^2\rfloor\) distinct targets for every prime. \hyperref[nested-primorials]{Proof}

\textbf{Corollary (complete coverage with many partners).} Assume Dirichlet GRH. At the radius \(R\) constructed in Theorem 2, for fixed \(0<\delta<1/2\) and \(\lfloor L\rfloor\le t\le X^\delta\), \[\fitmath{K_t(I;R,1)\asymp_\theta tL/\log L .}\] For each \(1\le t=o(L)\) the leading upper bound (2.1) itself suffices. The corresponding assertions at radius \(X^{17/30+o(1)}\) hold on the unconditional range \(17/30<\theta\le1\), with any fixed \(\delta<17/30\) positive and with the leading coefficient of that construction for \(t=o(L)\). \hyperref[complete-multiplicity]{Proof}

\protect\phantomsection\label{missed-primes}{}

\textbf{Proposition (primes missed by a short list).} Assume Dirichlet GRH, fix \(1/2<\theta\le1\) and \(0<\kappa<2\theta-1\), and write \(A=\log L\). On every sufficiently large prescribed block \(I=(X,X+X^\theta]\), every list of \(k\le\kappa L/A\) distinct nonzero signed shifts of magnitude at most \(X\) misses at least \[\fitmath{(1-o(1))\frac{X^\theta}{L}\frac{k!}{(16L)^k}=X^{\theta-o(1)}}\] prime sources, even with external prime targets allowed. The error is uniform over the lists. In particular any complete list for \(D\le X\) needs at least \((2\theta-1-o(1))L/A\) shifts. \hyperref[proof-missed-primes]{Proof}

\protect\phantomsection\label{one-partner-minimum}{}

\textbf{The one-partner minimum.} At the radius \(R=X^{1/2+o(1)}\) constructed in Theorem 2, write \(K_1(I;R,1)\) for the minimum number of nonzero signed shifts giving each prime \(p\in I\) a partner \(q\in I\) with \(q\ne p\). Partners may be shared. Set \(K_1=+\infty\) if no such cover exists. Under Dirichlet GRH, for each fixed \(1/2<\theta\le1\) and every sufficiently large real \(X\), the proposition and (2.1) give \[\fitmath{(2\theta-1-o(1))\frac{L}{\log L}
 \ \le\ K_1(I;R,1)\ \le\
 (e^{-\gamma}+o(1))\frac{L^2}{\log L}.}\] For \(\theta>7/12\), Theorem 3 below gives \(K_1(I;R,1)/(L/\log L)\to\infty\) unconditionally at this radius. The order of the complete-cover minimum remains open. For the unconditional construction at \(R_u=X^{17/30+o(1)}\) and \(\theta>17/30\), Theorem 1 with \(c=1/2\) gives \(K_1(I;R_u,1)\gg_\theta L/\log L\), and the upper coefficient on \(L^2/\log L\) is \((17/15)e^{-\gamma}\). The same stronger lower bound applies at \(R_u\) when \(\theta>7/12\), since both radii are below \(X^\beta\) for some fixed \(\beta<\theta\). \hyperref[complete-coverage-on-the-dyadic-block]{Unconditional construction} · \hyperref[one-partner-arguments]{Limits of the counting arguments}

\protect\phantomsection\label{density-one-budget}{}

\section*{Theorem 3. The budget for covering almost all primes}\label{theorem-3-the-budget-for-covering-almost-all-primes}

Fix \(7/12<\theta\le1\) and let \(1\le D=D(X)\le X\). If \(D/L\to\infty\), put \(g=\log\log(D/L)\). For each fixed \(C>0\) there is a \(\delta=\delta_{\theta,C}>0\) such that on every sufficiently large prescribed block every set \(J\) of at most \(\lfloor CL/g\rfloor\) nonzero signed shifts of magnitude at most \(D\) satisfies \[
 \#\{p\in P:\ p+h\text{ is composite for every }h\in J\}\ge\delta |P|.        \tag{3.1}
\] The list may be chosen after inspecting the block, and the primality test allows targets outside it. Conversely, a budget \(B(X)\) with \(B(X)g/L\to\infty\) suffices for a positive list to cover \((1-o(1))|P|\) with in-block partners. If \(D\le M L\) for a fixed \(M\), even the list of \textbf{all} shifts of that radius misses a fraction at least \(\delta_{\theta,M}>0\). Thus density one requires \(D/L\to\infty\) and, in that range, holds for some lists exactly when \(B(X)g/L\to\infty\). In particular at any fixed power radius \(D=\lfloor X^\beta\rfloor\), \(0<\beta\le1\), the budget scale is \(L/\log L\). \hyperref[all-shift-radii]{Proof for arbitrary radii}

\textbf{Corollary (extension using Li\textquotesingle s distribution estimate).} With Theorem 1.1 of R. Li\textquotesingle s \emph{Bombieri--Vinogradov theorem in shorter intervals} as input, Theorem 3 extends to \(4/7<\theta\le7/12\). Li\textquotesingle s display (1), equivalently its von Mangoldt form (3), permits any fixed \(0<\sigma<2\theta-8/7\) in (A.5). The same input gives lower coefficient \((2\theta-8/7)c/(2e^\gamma)-o(1)\) in (1.2) on this range. For \(\theta>7/12\) Theorem 3 uses the classical short-interval estimates. \hyperref[s-li-short-bv]{Li, Theorem 1.1 and displays (1), (3)}

For the construction set \(D_*=\min(D,Y)\), \(U=D_*/L\), and take the primorial \(W\) through \(\tfrac14\log U\). Then \(U\to\infty\), \(W=U^{1/4+o(1)}\), and \(d=W/\varphi(W)\sim e^\gamma\log\log U\sim e^\gamma g\). For \(D>Y\), both double logarithms are \(\log L+O_\theta(1)\). Set \(m=\min(\lfloor B(X)\rfloor,\lfloor D_*/W\rfloor)\). Both \(B(X)d/L\) and \(D_*d/(WL)\) tend to infinity, hence \(md/L\to\infty\). In each reduced class modulo \(W\), two primes missed by \(W,2W,\ldots,mW\) must be more than \(mW\) apart, as the later one would otherwise cover the earlier. At most \(\varphi(W)(1+Y/(mW))\) primes are missed. Dividing by \(|P|\sim Y/L\) gives \(o(1)\) since \(\varphi(W)L/Y\le W/(dU)\to0\). Necessity follows by applying (3.1), or the bounded-radius conclusion, on a subsequence.

\textbf{Quantitative bounds on the three-quarter block.} Take \(Y=X^{3/4}\), \(A=\log L\) and \(D=\lfloor X^\beta\rfloor\), with \(37/100<\beta<3/4\). The lower threshold \(37/100\) comes from the detector height \(X^u\) with \(\max(0.62,1-\beta)<u<0.63\) in Appendix B. There is a constant \(\lambda_\beta>0\) such that, for each \(v=v(X)\to\infty\) with \(v\le\lambda_\beta(L/A)^{1/3}\), a positive list of size at most \[
 (e^{-\gamma}+o(1))\frac{Lv}{\log(L/v)}                                      \tag{3.2}
\] has missed fraction at most \(e^{-v}\). In particular, at \(\beta=0.3701\) and \(v=A\), at most \((e^{-\gamma}+o(1))L\) positive shifts leave a missed fraction at most \(1/L\). At \(v=\lambda_\beta(L/A)^{1/3}\) a list of size \(O_\beta(L(L/A)^{1/3}/A)\) leaves a missed fraction at most \(\exp(-\lambda_\beta(L/A)^{1/3})\). For a fixed \(C>0\), choosing a positive shift with maximum new coverage at each step leaves a fraction at most \(e^{-e^\gamma C}+o(1)\) after \(\lfloor CL/A\rfloor\) choices. For every list in (3.1) the missed fraction on the three-quarter block is also at least \(1-8e^\gamma C-o(1)\), positive for \(C<1/(8e^\gamma)=0.0701824\ldots\). Indeed the per-shift sieve and the sum over selected shifts in the proof of (1.2), with \(t=1\), bound the total covered fraction by \(8e^\gamma C+o(1)\). For larger \(C\) the fourth moment gives a positive, unevaluated bound. Appendix B gives tests using three and five overlap counts and the exact fixed-budget limit under a uniform prime-tuple hypothesis. \hyperref[quantitative-shift-budgets]{Rates and overlap bounds}

\protect\phantomsection\label{random-partner-law}{}

\section*{Theorem 4. Partner counts for one random list}\label{theorem-4-partner-counts-for-one-random-list}

Keep \(Y=X^{3/4}\), \(A=\log L\), \(37/100<\beta<3/4\) and \(H=\lfloor X^\beta\rfloor\). Fix \(C\ge1\). For some \(\lambda_{\beta,C}>0\) the following holds uniformly for \(1\le v\le\lambda_{\beta,C}U_X\), where \(U_X=(L/A)^{1/3}\).

Take the largest primorial at most \(\exp(L/(A^2(1+v)))\), with the possible deletion of one prime specified \hyperref[prime-counts-averaged-over-the-reduced-classes]{at the start of Appendix B}. Denote the resulting modulus by \(w\) and put \[\fitmath{b=\frac{w}{\varphi(w)L},\qquad M=\lfloor H/w\rfloor,\qquad
 K=\lceil v/b\rceil,\qquad \pi_j(v)=e^{-v}v^j/j!.}\] Draw one uniformly random \(K\)-element subset \(\mathcal J\) of \(\{w,2w,\ldots,Mw\}\). For each source prime let \(J_p=\#\{h\in\mathcal J:p+h\in P\}\). Then \[
 \max_{0\le j\le Cv}
 \left|\frac{\#\{p\in P:J_p=j\}}{|P|\pi_j(v)}-1\right|
     \ \longrightarrow\ 0\qquad\text{in probability}. \tag{3.3}
\] All sources use the \textbf{same} list. Probability refers to that list for a given block. The error bound is uniform in the start. There is no assertion that one list works at every start simultaneously. For bounded \(v\), apply (3.3) with arbitrarily large fixed \(C\) (its range eventually contains all bounded \(v\)). Truncation and the total mass identity also give convergence in total variation to the indicated Poisson law. For \(v\to\infty\) take the constant \(\lambda_{\beta,C}\) small enough for \(\max(C,2)\) and use that larger range and the vanishing upper Poisson tail to obtain the same conclusion.

In particular, the missed fraction is typically \((1+o(1))e^{-v}\). With \(v=A\) this is \((1+o(1))/L\) for a list of \((e^{-\gamma}+o(1))L\) positive shifts. At fixed \(v=e^\gamma\) the budget is asymptotic to \(L/A\) and the missed fraction tends in probability to \(e^{-e^\gamma}\). This describes random lists from this pool. It gives no lower bound for an optimally chosen adaptive list.

For a growing number of partners, \((3.14619\ldots e^{-\gamma}+o(1))L\) shifts suffice to give at least \(\lceil A\rceil\) distinct partners to all but a fraction \(1/L\) of the primes. The constant comes from the lower tail of the distribution in (3.3). \hyperref[partner-frequencies]{Proof and general partner threshold}

\hyperref[distinct-assignment]{Appendix C} treats a different requirement. In a Goldbach representation \(N=p+q\) with \(p\le L^2\), shift only \(q\). One list of \((e^{-\gamma}+o(1))L\) shifts suffices, for almost all even \(N\) in the block, to send \textbf{all} their existing representations to pairwise distinct totals in the block. The assignments may depend on \(N\).

An even integer with no representations satisfies this requirement automatically. \hyperref[sampling-a-representation]{Corollary C.2} samples a representation uniformly from the whole block and asks whether \textbf{every} representation of its total can move at once. Fix the pool above at \(v=A\) and vary the list size \(K\). The transition from zero to one occurs at \(Kb=\log\mu+O(1)\), where \(\mu\) is the number of odd primes through \(L^2\) divided by \(L\). At the centre the success probability is at most \(1/(2e)+o_{\mathbb P}(1)\). At each fixed offset in this window, counting by representation gives a strictly smaller success fraction than counting by even integer with probability tending to one.

\section*{Comparison with additive complements and prime gaps}\label{comparison-with-additive-complements-and-prime-gaps}

For each fixed \(C>0\), OpenAI\textquotesingle s divisor-square argument gives a positive lower limit for the fraction of indices \(i\le n\) with \(p_{i+1}-p_i>C\log p_i\) as \(n\to\infty\). Theorem 3 uses a prime source on a prescribed short block and keeps the congruences of an arbitrary list of distinct offsets, including polynomial-sized offsets chosen from the block. The short-interval distribution theorems of Perelli--Pintz--Salerno and Timofeev estimate the sums restricted to prime sources. \hyperref[s-large-gaps]{OpenAI, §§3--5} · \hyperref[s-pps]{Perelli, Pintz and Salerno} · \hyperref[s-timofeev]{Timofeev}

\protect\phantomsection\label{two-adjacent-gaps}{}

The bounded-radius case of Theorem 3 counts primes with a large gap on each side. Let \(p_n\) be the \(n\)th prime and fix \(M>0\). Using every nonzero shift of either sign through distance \(\lfloor M\log X\rfloor\) and allowing targets outside the block, a source \(p_n\) is missed exactly when \[\fitmath{\min\{p_n-p_{n-1},\,p_{n+1}-p_n\}>M\log X .}\] Thus at least \(\delta_{\theta,M}|P|\) primes satisfy this inequality in every sufficiently large prescribed block for fixed \(7/12<\theta\le1\). Ford, Maynard and Tao study the maximum over centers of the minimum gap in a chain. \hyperref[s-gap-chains]{Ford--Maynard--Tao, §1}

The following distinction concerns the choice of block. A list optimized separately on each block can depend on its primes. A common arithmetic progression also gives the order in (1.2) simultaneously over eligible starts in a dyadic range. For complete coverage with one shared list, the two ends of the block impose separate requirements on its positive and negative shifts. The complete lists can also satisfy additive and residue constraints. \hyperref[one-list-many-starts]{Common lists across starts} · \hyperref[structured-shifts]{Structured lists}

The unconditional complete-cover bound below applies to every prescribed block with fixed \(17/30<\theta\le1\). The exponent \(17/30\) comes from the all-moduli case of Chen--Gupta--Li\textquotesingle s short-interval prime number theorem in progressions, applied after one possible exceptional conductor is removed. \hyperref[s-cgl]{Chen--Gupta--Li, Corollary 1.4} \hyperref[complete-coverage-on-the-dyadic-block]{Unconditional corollary}

Funkhouser, Goldston, D. Sengupta and J. Sengupta count pairs of primes in the same residue class modulo a primorial to find a single frequent difference. In Theorem 1 we repeat that count on the uncovered primes in intervals of length at most \(D\). The lower bound estimates how many sources any proposed list can cover. \hyperref[s-funk]{Funkhouser et al., Lemma 5 and (86)--(91)}

Erdős covers every integer in \((n^{5/8},n)\) by a prime plus one of \(O((\log n)^2)\) shifts. Ruzsa gives \(O_\varepsilon(\log n)\) shifts for a fraction \(1-\varepsilon\) of the integers. Here every prime source is already coprime to the primorial \(W\). Restricting shifts to multiples of \(W\) increases the hit probability by \(W/\varphi(W)\), and counting sources near the ends separately retains the coefficient \(e^{-\gamma}\) with both primes in the block. \hyperref[s-erdos]{Erdős, finite covering lemma} · \hyperref[s-ruzsa]{Ruzsa, Lemma 2.1}

\protect\phantomsection\label{proof-of-theorem-5}{}

\section*{Proof of Theorem 1}\label{proof-of-theorem-1}

\textbf{A lower bound for every choice of shifts.} Put \(F(n)=\prod_{\ell\mid n,\ \ell>2}(\ell-1)/(\ell-2)\), over primes \(\ell\). The number of primes in \(I\) covered by a nonzero shift \(h\) is \(\ll_\theta F(|h|)Y/L^2\), uniformly for \(|h|\le D\). For even \(h\), sieve the smaller of \(p,p+h\) in a translated interval of length \(Y\) with offsets \(0,|h|\). Each odd \(\ell\mid h\) replaces the ordinary factor \(1-2/\ell\) by \(1-1/\ell\). Choose a sufficiently large fixed \(u\) and sieve up to \(z=Y^{1/(2u)}\). Mertens\textquotesingle{} product gives the asserted order, the divisor remainder is \(O(\sqrt Y\log Y)\) and pairs with an entry at most \(z\) contribute \(O(z)\). An odd shift has at most one hit for large \(X\). \hyperref[s-gor]{Gorodetsky, Lemma 1.4}

For real \(v\ge3\), expand the multiplicative function \(F(n)^v\) as a divisor sum with nonnegative coefficients. Counting multiples of each divisor gives \[\fitmath{\frac1D\sum_{n\le D}F(n)^v\le
\prod_{2<\ell\le D}\left(1+\frac{F(\ell)^v-1}{\ell}\right)
\le \big(C\log(2v)\big)^v}\] for an absolute constant \(C\). Indeed, for \(\ell\le v\) each factor is at most \(F(\ell)^v\) and \(\prod_{2<\ell\le v}F(\ell)\ll\log(2v)\) by Mertens. For \(\ell>v\), \(F(\ell)^v-1\ll v/\ell\), and \(v\sum_{n>v}n^{-2}=O(1)\).

In a list of \(K\) shifts each absolute value occurs at most twice. Hölder with \(v=\max(3,\log(2D/K))\) gives \[
\sum_h F(|h|)\ll K(2D/K)^{1/v}\log(2v)
 \ll K\log(e+\log(2D/K)).                                  \tag{1.3}
\] Since \(|P|\gg_\theta Y/L\), covering \(c|P|\) sources requires \(K\log(e+\log(2D/K))\gg_{\theta,c}L\). Its left side increases on \(0<K\le2D\). Put \(g=\log\log(D/L)\). At \(K=\varepsilon L/g\) it equals \((\varepsilon+o(1))L\) for each fixed \(\varepsilon>0\). Choosing \(\varepsilon\) sufficiently small proves the lower bound.

\textbf{Constructing one list for the block.} Put \(D_0=\min(D,Y/\log Y)\) and take the largest primorial \(W\le\sqrt{D_0/L}\). Then \(D_0/L\to\infty\), \(D_0/Y=o(1)\) and \(\log\log(D_0/L)\sim g=\log\log(D/L)\). Indeed, when \(D\) is capped, both inner logarithms are \(\theta L+O(\log L)\). The prime number theorem and Mertens\textquotesingle{} product give \(W/\varphi(W)\sim e^\gamma g\).

Let \(\mathcal U\) be the set of uncovered prime sources and put \(b=|\mathcal U|\). For each reduced residue class \(a\bmod W\), let \(f_a(t)\) count the elements of \(\mathcal U\) in that class and in \((t-D_0,t]\). Put \(R_{\mathcal U}(h)=|\{p\in\mathcal U:p+h\in\mathcal U\}|\). Each point contributes on an interval of length \(D_0\), and each pair at distance \(jW<D_0\) shares a length \(D_0-jW\). Applying Cauchy--Schwarz on the \(\varphi(W)\) classes and their common supporting interval of length \(Y+D_0\) gives \[\fitmath{D_0 b+2\sum_{1\le j<D_0/W}(D_0-jW)R_{\mathcal U}(jW)
=\sum_a\int f_a(t)^2\,dt
\ge \frac{D_0^2 b^2}{\varphi(W)(Y+D_0)}.}\] While \(b\ge(1-c)|P|\), the ratio of the diagonal term to this lower bound is \(\ll_{\theta,c} LW/D_0\le\sqrt{L/D_0}=o(1)\). The total off-diagonal weight is \((1+O(W/D_0))D_0^2/W\). Thus one positive shift covers at least \((1-o(1))Wb^2/(\varphi(W)(Y+D_0))\) uncovered sources with targets in \(I\). Any shift giving positive gain is new. At each step \(|P|/b\) increases by at least \((1-o(1))|P|W/(\varphi(W)(Y+D_0))\), unless the step finishes the cover. Starting from \(b=|P|\) and stopping at \(b\le(1-c)|P|\) gives the stated positive-shift coefficient.

For each fixed \(c<1\) these lists use \(o(L)\) positive shifts. Letting \(c\) increase to \(1\) sufficiently slowly gives \(o(L)\) shifts covering a fraction \(1-o(1)\) along every allowed radius function. For the contiguous list \(2,4,\ldots,2K\), the same moment bound above with radius \(2K\) gives \(\sum_h F(|h|)\ll K\). Its covered fraction is \(O_\theta(K/L)\), tending to zero for \(K=o(L)\).

\protect\phantomsection\label{signed-coefficient}{}

\textbf{The signed-shift coefficient.} Use the whole set \(P\) as targets in the moving windows. Put \(T=D_0\) and take \(f_a\) as above for \(\mathcal U=P\). For \(p\in P\), put \[\fitmath{S_p=\sum_{\substack{q\in P\\q\equiv p\bmod W}}(T-|p-q|)_+
    =\int_p^{p+T} f_{p\bmod W}(v)\,dv .}\] Cauchy--Schwarz gives \(T^2/S_p\le\int_p^{p+T}1/f_{p\bmod W}(v)\,dv\), since the window contains \(p\) almost everywhere on that interval. Sum over \(p\). Where a class has a nonempty window, its \(f_a(v)\) contributions of \(1/f_a(v)\) sum to one. Thus \[\fitmath{\sum_{p\in P}\frac{T^2}{S_p}\le (Y+T)\varphi(W).}\] Draw a signed multiple \(h\) of \(W\) with weight \((T-|h|)_+/Z\), where \(Z=\sum_{j\in\mathbb Z}(T-|jW|)_+\sim T^2/W\). The auxiliary draw includes zero. Write \(u_p=S_p/Z\) and \(\rho=|P|T^2/(Z(Y+T)\varphi(W))\). The preceding inequality says \(\mathbb E_p(\rho/u_p)\le1\) for a uniformly chosen source. A draw gives \(p\) a different target with probability \(u_p-T/Z\).

Fix \(a>0\) and take \(k=\lceil a/\rho\rceil\) independent draws. The expected missed fraction is at most \(e^{kT/Z}\mathbb E_p\exp(-a/(\rho/u_p))\). Here \(kT/Z=o(1)\) because \(LW/T=o(1)\). An increasing concave majorant of \(y\mapsto e^{-a/y}\) is \(y/(ea)\) on \(0\le y\le a\) and \(e^{-a/y}\) on \(y\ge a\). Indeed \(v e^{-v}\le e^{-1}\) gives \(e^{-a/y}\le y/(ea)\), and the exponential piece is concave for \(y\ge a\) with the same slope at \(a\). Jensen\textquotesingle s inequality bounds the expectation by the majorant at one, giving \(e^{-a}\) for \(a\le1\) and \(1/(ea)\) for \(a\ge1\). Taking \(a>\Phi(c)\) makes the missed fraction less than \(1-c\) for some list. Discard zero and duplicates. Since \(\rho\ge(\lambda+o(1))e^\gamma g/L\), letting \(a\downarrow\Phi(c)\) proves the coefficient.

\protect\phantomsection\label{proof-several-partners-fixed-fraction}{}

\textbf{Proof of (1.2).} A list of \(K\) shifts that supplies \(t\) partners for a fraction \(c\) gives at least \(tc|P|\) ordered prime pairs. The selected-shift estimate (1.3) therefore gives \(K\log(e+\log(2D/K))\gg_{\theta,c} tL\). Write \(U=D/(tL)\) and \(g_t=\log\log U\). At \(K=\varepsilon tL/g_t\) the left side is \((\varepsilon+o(1))tL\) for fixed \(\varepsilon>0\) as \(U\to\infty\). Monotonicity gives the lower bound in (1.2). Summing the sieve over all shifts also bounds the number of sources with \(t\) partners by \(O_\theta(DY/(tL^2))\), which proves the assertion for \(D=o(tL)\).

For the upper bound take the largest primorial \(W\le\sqrt U\), so \(W/\varphi(W)\sim e^\gamma g_t\). Partition \(I\) into \(\lceil Y/D\rceil\) intervals of length at most \(D\) and then into reduced residue classes modulo \(W\). There are at most \(B=\lceil Y/D\rceil\varphi(W)\) cells. Fix \(\varepsilon=(1-c)/3\). Cells with fewer than \(\varepsilon|P|/B\) primes contain in total at most \(\varepsilon|P|\) sources. Each other source has at least \(\varepsilon|P|/B-1\) different partners in its own cell. This quantity is \(\gg_{\theta,c}D/(\varphi(W)L)\), since \(D/(\varphi(W)L)\ge t\sqrt U\to\infty\).

Choose a uniformly random \(k\)-element subset of the \(M=2\lfloor D/W\rfloor\) signed nonzero multiples of \(W\). For each source in a large cell its partners there give distinct shifts. The fraction of the pool they occupy is \(\gg_{\theta,c}W/(\varphi(W)L)\). With \(k=\lceil C t L\varphi(W)/W\rceil\) one has \(k/M=o(1)\), and the mean number \(\mu\) of sampled partners is at least \(C't\), where \(C'\) can be made arbitrarily large by increasing \(C\). The hypergeometric variance is at most \(\mu\) by the nonpositive covariance of two different inclusion indicators. Chebyshev\textquotesingle s inequality bounds the probability of fewer than \(t\) partners by \(\mu/(\mu-t)^2\le\varepsilon\) for \(C\) sufficiently large. The expected fraction failing is at most \(2\varepsilon<1-c\). Some list of the stated size therefore suffices on this block.

\protect\phantomsection\label{lower-coefficient}{}

\textbf{The lower coefficient.} Use \(\alpha=s_\theta\) in the unconditional ranges above, or \(\alpha=\theta-1/2\) under Dirichlet GRH. Every even nonzero shift \(h\) has at most \[\fitmath{\left(\frac{2}{\alpha}+o(1)\right)\mathfrak S_h\,Y/L^2,\qquad
 \mathfrak S_h=2C_2 F(|h|),\qquad
 C_2=\prod_{\ell>2}\left(1-\frac1{(\ell-1)^2}\right)}\] prime hits, uniformly for \(|h|\le X\) and allowing external targets. For the unconditional proof fix \(\rho<\alpha/2\). Choose a smooth probability density \(f\) supported inside \((0,\rho)\) with \(\int f^2\) arbitrarily close to \(1/\rho\), and use the function \(v\mapsto\int_v^\infty f(x)\,dx\) in the one-coordinate square in (A.4). On \(p+h\) prime and larger than \(X^\rho\) the square is one. At most \(X^\rho+1\) sources per shift have a smaller prime target. The square has support budget \(2\rho<\alpha\) and main coefficient \(\int f^2\). Since \(\log p/L=1+o(1)\) uniformly and \(\mathfrak S_h\ge2C_2\) for even \(h\), the error is uniform relative to \(\mathfrak S_h Y/L^2\). Let \(\rho\uparrow\alpha/2\) after the limit in \(X\). This gives \(2/\alpha\) using only short-interval prime distribution at fixed exponents strictly below \(\alpha\). \hyperref[proof-density-one-budget]{Short-interval distribution and the divisor square}

For the Dirichlet-GRH alternative, sieve \(p+h\) on the prime sources at level \(D_1=X^\alpha/L^B\) and \(z=\sqrt{D_1}\), with \(B\) sufficiently large. At odd primes \(\ell\nmid h\) the removed progression has density \(1/(\ell-1)\) among prime sources. At the remaining primes it has density zero. For squarefree \(d\) composed of the sieving primes the main term is \((\operatorname{li}(X+Y)-\operatorname{li}(X))/\varphi(d)\) and the error is \(O(\sqrt X L)\). Summation up to \(D_1\) costs \(o(Y/L^2)\). Targets at most \(z\) account for at most \(O(z)\) additional hits. \hyperref[s-mv]{Progression estimate}

The one-dimensional upper linear sieve at \(s=2\) has multiplier \(e^\gamma+o(1)\). Its dimension bound is uniform in \(h\) since omitting primes decreases the inverse sieve product on each segment. The product at \(z\) is at most \((1+o(1))e^{-\gamma}\mathfrak S_h/\log z\) by Mertens\textquotesingle{} formula, extending the factors \(F(\ell)\) for \(\ell\mid h\) to all such primes. This proves the hit estimate. An odd shift has at most one hit. \hyperref[s-fi]{Friedlander--Iwaniec, Chapter 12}

To sum over a selected list, put \(S(n)=2C_2 F(n)\) for all \(n\ge1\). For \(v\to\infty\) the divisor expansion above gives \[\fitmath{\left(D^{-1}\sum_{n\le D} S(n)^v\right)^{1/v}
 \le(e^\gamma+o(1))\log v .}\] Indeed split the product at \(y=v\log v\). Below \(y\) the bound after taking the root is \(2C_2\prod_{2<\ell\le y}F(\ell)\sim e^\gamma\log y\). This follows by multiplying the twin-prime factors into \(F(\ell)\), leaving \((1-1/\ell)^{-1}\). Above \(y\) the logarithm of the product before taking the root is \(O(v\sum_{n>y}n^{-2})=O(1/\log v)\). For \(U=2D/K\to\infty\) take \(v=\log U\sqrt{\log\log U}\) in Hölder. Then \(U^{1/v}=1+o(1)\) and \(\sum_{h}S(|h|)\le(e^\gamma+o(1))K\log\log U\).

There must be at least \(ct|P|\) ordered hits. Here \(|P|\sim Y/L\). Test any fixed coefficient \(b<\alpha c/(2e^\gamma)\) by taking \(K=\lfloor b\,tL/\log\log(D/(tL))\rfloor\), padding a shorter list if necessary. At this size \(\log\log U\sim\log\log(D/(tL))\). The preceding hit bound falls short of \(ct|P|\), proving the stated lower coefficient.

\protect\phantomsection\label{proof-of-theorem-7}{}

\section*{Proof of Theorem 2}\label{proof-of-theorem-2}

\textbf{Prime counts near a source.} Take the largest primorial \(W\le\exp(L/\log L)\) and put \(m=\lceil\sqrt X\,L^2\rceil\), \(R=mW\) and \(d=W/\varphi(W)\). If \(w\) is the largest prime in \(W\), the prime number theorem gives \(w\sim L/\log L\). Hence \(W=X^{o(1)}\) and Mertens\textquotesingle{} product gives \(d\sim e^\gamma\log L\). In particular \(R=X^{1/2+o(1)}\le X^\theta\) eventually for each fixed \(\theta>1/2\).

Write \(\pi(t;W,a)\) for the number of primes at most \(t\) in the class \(a\bmod W\). Uniformly for \((a,W)=1\) and \(X\le t\le2X\), the prime number theorem in progressions under Dirichlet GRH gives \[
\pi(t;W,a)=\frac{\operatorname{li}(t)}{\varphi(W)}+O(\sqrt X\,L).           \tag{2.5}
\] The implied constant is absolute. The GRH estimate is uniform in the growing modulus \(W\). \hyperref[s-mv]{Montgomery--Vaughan, Corollary 13.8, (13.24), p. 426}

Let \(I=(X,X+Y]\) with \(R\le Y\le X\). For each integer \(n\in I\) coprime to \(W\), use the window \((u,v]=(\max(X,n-R),\min(X+Y,n+R)]\). Its length is \[\fitmath{s_n=\min(R,n-X)+\min(R,X+Y-n)\ge R,}\] since the two distances to the ends of \(I\) sum to \(Y\ge R\). Each prime \(q\ne n\) in this window congruent to \(n\bmod W\) gives a distinct shift \(q-n=\pm jW\) with \(1\le j\le m\). Subtracting (2.5) at the two endpoints and excluding \(n\) costs at most one additional prime. Since \(\operatorname{li}(v)-\operatorname{li}(u)=(s_n/L)(1+O(1/L))\), there are at least \((1-\delta_X)s_n/(\varphi(W)L)\) such shifts. Using \(s_n\ge R\) and \(R/\varphi(W)=md\), the common nonnegative relative error satisfies \[\fitmath{\delta_X\ll\frac1L+\frac{\sqrt X\,L^2}{md}\le\frac1L+\frac1d=o(1).}\]

\textbf{Counting the uncovered sources.} Draw a shift uniformly from the \(2m\) allowed values and put \(b_X=(1-\delta_X)d/L\). The hit probability for \(n\) is at least \(b_Xs_n/(2R)\). It is at least \(b_X\) where \(s_n=2R\) and at least \(b_X/2\) everywhere else. The latter sources lie within \(R\) of a block end, so there are at most \(2R+2\) of them, even if the two boundary strips overlap.

Make \(k=\lceil 2\log(4(R+1))/b_X\rceil\) independent draws. For a given source the probability of missing it is a product over the draws. Summing these probabilities bounds the expected number of uncovered coprime sources by \[\fitmath{(X+1)e^{-kb_X}+(2R+2)e^{-kb_X/2}
\le \frac{X+1}{16(R+1)^2}+\frac12<1}\] for all sufficiently large \(X\). Some outcome covers every such source. Discard repeated shifts. Every prime in \(I\) is coprime to \(W\), and every counted target differs from its source. Finally, \(2\log(4(R+1))\sim L\) and \(b_X\sim e^\gamma\log L/L\), which gives (2.1) uniformly in \(Y\).

\protect\phantomsection\label{boundary-refinement}{}

\subsubsection*{Boundary distances and the choice of primorial}\label{boundary-distances-and-the-choice-of-primorial}

Suppose \(2R\le Y\le X\). Write \(b\) for a uniform parameter such that the probability of a hit at \(n\) in one draw is at least \(b s_n/(2R)\), as in the proof above. For \(k\) independent draws set \(z=kb/2\). Interior sources have miss probability at most \(e^{-2z}\). For a source at distance \(v\le R\) from the nearer end the bound is \(e^{-z(1+v/R)}\). The distances from either end are spaced by one among integer sources. Summing the decreasing function \(e^{-zv/R}\) on each side costs at most \(1+\int_0^R e^{-zv/R}\,dv\). Hence the expected number \(M\) of uncovered coprime sources satisfies \[
\mathbb E M\le (Y+1)e^{-2z}+2(1+R/z)e^{-z}.                    \tag{2.3}
\] Let \(W_0(t)\) be the positive solution of \(W_0(t)e^{W_0(t)}=t\) for \(t>0\). Take \(k=\lceil 2W_0(8R)/b\rceil\). Then \(2Re^{-z}/z\le1/4\). If \(Y(\log R)^2=o(R^2)\), the other terms in (2.3) tend to zero, since \(e^{-W_0(8R)}=W_0(8R)/(8R)\). Some list covers every coprime source. At the parameters of (2.1) both length conditions hold eventually for each fixed \(\theta>1/2\). Since \(W_0(8R)=\log(8R)-\log\log(8R)+o(1)\), this reduces the sufficient number of draws at the same \(R,b=b_X\) by \((2e^{-\gamma}+o(1))L\).

For (2.2) take \(u=W_0(L/(2e))\), \(t=L/(2u)\), and let \(W\) be the largest primorial at most \(e^t\). Put \(d=W/\varphi(W)\), \(m=\lceil\sqrt X\,L^2A^3/d\rceil\) and \(R=mW\). If \(w\) is the largest prime dividing \(W\), the next prime is \(O(w)\), so \(\log W=t+O(\log t)\) and \(w\sim t\). We use \(d=e^\gamma\log t+o(1)\) with additive error. Indeed partial summation of the RH estimate \(\sum_{p\le v}\log p=v+O(\sqrt v\log^2 v)\) gives \(\sum_{p\le w}1/p=\log\log w+C+O(w^{-1/2}\log w)\) for a constant \(C\). The tail of the higher powers in the logarithm of the Euler product is \(O(1/w)\). Mertens\textquotesingle{} product identifies the combined constant as \(\gamma\), giving \(d=e^\gamma\log w+o(1)\).

The relative error from (2.5) here is \(O(L^{-1}+A^{-3})\), so one may take \(b=(1-A^{-2})d/L\). Also \(\log R=L/2+t+O(A)\). In particular \(2R\le X^\theta\) eventually and \(X(\log R)^2=o(R^2)\). Substitution in (2.3) gives the upper bound \[\fitmath{e^{-\gamma} L\,\frac{L+2t}{\log t}+o(L^2/A^2).}\] For \(t>1\) the sign of the derivative of \((L+2t)/\log t\) is that of \(2t(\log t-1)-L\). Our choice satisfies \(t(\log t-1)=L/2\), where the quotient equals \(L/u\). Finally \(u+\log u=A-1-\log 2\), so \(u=A-\log A-1-\log 2+o(1)\). Expanding \(1/u\) proves (2.2). This choice gives \(\log R=L/2+L/(2u)+O(A)\) for the same covering list.

\protect\phantomsection\label{complete-coverage-on-the-dyadic-block}{}

\section*{Complete coverage without Dirichlet GRH}\label{complete-coverage-without-dirichlet-grh}

\textbf{Corollary.} Fix \(17/30<\theta\le1\). For every sufficiently large real \(X\), a list of distinct nonzero signed shifts sends each prime of \((X,X+X^\theta]\) to another prime in that interval, with \[\fitmath{|\mathcal H|\le\left(\frac{17}{15}e^{-\gamma}+o(1)\right)\frac{L^2}{\log L},
\qquad \max_{h\in\mathcal H}|h|\le X^{17/30+o(1)}.}\]

\protect\phantomsection\label{modified-primorial}{}

\textbf{Lemma (prime counts for the modified primorial).} Let \(W\) be the largest primorial at most \(\exp(L/\log L)\). If a primitive conductor inducing a character modulo \(W\) has a real zero with \(1-\beta\le 1/(13\log(3W))\), delete the largest prime factor of that conductor. Write \(w\) for the resulting modulus, or \(W\) if no deletion occurs. Fix \(17/30<\alpha<1\). Uniformly for reduced classes \(a\bmod w\), \(X\le u<v\le3X\) and \(X^\alpha\le \ell=v-u\le3X^\alpha\), \[\fitmath{\pi(v;w,a)-\pi(u;w,a)=(1+o_\alpha(1))\,\frac{\ell}{\varphi(w)L}.}\]

\textbf{Proof.} At most one exceptional character can require deletion. Along any sequence of deletions the removed prime tends to infinity. Otherwise the squarefree conductor would range over a fixed finite set and its primitive nonprincipal \(L\)-function would have zeros tending to one. Thus \(\log w\sim L/\log L\) and \(w/\varphi(w)\sim e^\gamma\log L\). Each primitive character inducing one modulo \(w\) also induces one modulo \(W\), and the deleted conductor no longer divides \(w\). Every remaining exceptional real zero consequently has \(1-\beta\gg1/\log W\). For all other zeros the Vinogradov--Korobov region gives width \(\gg(\log W+L^{2/3}(\log L)^{1/3})^{-1}\) up to any fixed polynomial height. Decreasing the constant gives a zero-free width \(\eta\) for the whole product modulo \(w\) with \(\eta\log u\gg\log L\to\infty\). \hyperref[s-tz]{Thorner--Zaman, Remark 1.3 and (2.4)}

Choose \(0<\varepsilon<(\alpha-17/30)/3\). Since \(w=X^{o(1)}\), we have \(w<\ell/u^{17/30-\varepsilon}\) and \(\ell/\varphi(w)\ge u^{1/2+\varepsilon}w^{1/6}+u^{17/30+\varepsilon}\). The height \(u^{\varepsilon/3}(u/\ell)^{1+o(1)}\) lies in the region just checked. The all-moduli estimate in Corollary 1.4 of Chen, Gupta and Li gives a von Mangoldt sum \((1+o_\alpha(1))\ell/\varphi(w)\) on this window, uniformly in its start and reduced class. Prime powers of exponent at least two contribute \(O(\sqrt X L^2)=o(\ell/\varphi(w))\), and the remaining weights are \(L+O(1)\). This proves the lemma. \hyperref[s-cgl]{Chen--Gupta--Li, Corollary 1.4, version 2}

\textbf{Proof of the corollary.} Fix \(17/30<\alpha<\theta\) and take \(m=\lceil X^\alpha/w\rceil\), \(R=mw\). The windows in the proof of Theorem 2 have lengths in \([R,2R]\subset[X^\alpha,3X^\alpha]\). The lemma gives hit probability at least \(b=(1-o_\alpha(1))w/(\varphi(w)L)\) in the interior and \(b/2\) at the boundary, after discarding any self-target. The same expectation bound with \(\lceil2\log(4(R+1))/b\rceil\) draws applies since \(R^2/X\to\infty\). It gives radius \(X^{\alpha+o(1)}\) and coefficient \(2\alpha e^{-\gamma}+o_\alpha(1)\). More generally the boundary term gives the coefficient \(2\alpha e^{-\gamma}\) whenever the same uniform reduced-class estimate and primorial density hold at exponent \(\alpha\ge1/2\). Indeed the expectation bound suffices once \(kb\ge\max\{\log(4(X+1)),2\log(8(R+1))\}\). The two constructions use \(\alpha=1/2\) under Dirichlet GRH and exponents tending to \(17/30\) unconditionally. For a sequence \(\alpha_j\downarrow17/30\), choose successively larger thresholds beyond which both bounds hold for all real starts with errors at most \(1/j\). Using the \(j\)th construction until the next threshold gives both assertions for the same list.

With external targets, every source has the full forward window \((p,p+R]\). Uniform draws from \(w,2w,\ldots,mw\) hit with probability at least \(b\) everywhere, so \(\lceil\log(2(X+1))/b\rceil\) draws give coefficient \(e^{-\gamma}\). The published theorem of Thorner and Zaman also gives the in-block construction directly for fixed \(7/12<\alpha<\theta\), since \(\ell/\varphi(w)\ge v^{7/12+\varepsilon}\) for sufficiently small fixed \(\varepsilon>0\) and their relative error tends to zero for this modulus. It gives upper coefficient \(7e^{-\gamma}/6\) on that range. \hyperref[s-tz]{Thorner--Zaman, Theorem 1.1 and Remark 1.3}

The unconditional in-block list may also be chosen entirely in the class \(2\bmod4\). Apply the exceptional-character test in the lemma first at modulus \(2W\), using \(1/(13\log(6W))\) for the test width. If a deletion is needed, remove the largest odd prime of the exceptional conductor from \(W\) and call the resulting primorial divisor \(w\). Along any sequence of deletions that odd prime tends to infinity, since the conductors divide \(2W\), have \(2\)-part at most four, and bounded odd factors would leave only finitely many possible conductors. Thus for all large \(X\) the deletion is possible, \(w\) is even and squarefree, and \(w/\varphi(w)\sim e^\gamma\log L\). With no deletion take \(w=W\). The zero-free region and both size conditions in the lemma apply to \(2w=X^{o(1)}\), which still divides the tested modulus and excludes the deleted conductor. Given a coprime source \(n\), count primes in the reduced class \(n+w\bmod 2w\) and sample only odd multiples \(\pm iw\) with \(1\le i\le m\). The prime-count main term is halved since \(\varphi(2w)=2\varphi(w)\), and the pool now has \(2\lceil m/2\rceil\) choices. Thus the single-draw lower bounds and the leading list coefficient also hold with this restriction. \hyperref[s-tz]{Zero-free region} · \hyperref[s-cgl]{Chen--Gupta--Li, Corollary 1.4}

\protect\phantomsection\label{nested-primorials}{}

\section*{Refinements of the complete-cover bounds}\label{refinements-of-the-complete-cover-bounds}

\subsubsection*{Boundary-dependent radii under Dirichlet GRH}\label{boundary-dependent-radii-under-dirichlet-grh}

We prove (2.4) using Dirichlet GRH. Put \(t_0=L/F\), \(t_j=2^{-j}t_0\) and stop at the first \(J\) with \(t_J\le L/A^2\). Let \(Q_j\) be the largest primorial at most \(\exp(t_j)\) and \(d_j=Q_j/\varphi(Q_j)\). All \(Q_j\) divide \(Q_0\). The Mertens estimate used for (2.2) gives \(d_j=e^\gamma\log t_j+o(1)\) uniformly, since \(L/(2A^2)<t_J\) and \(J=O(\log A)\). Choose the same integer \[\fitmath{m=\lceil\sqrt X\,L^2 A^3/d_0\rceil,\qquad R_j=mQ_j}\] at every scale. Thus \(\log R_j\le L/2+t_j+3A\) for large \(X\), and \(2R_0\le Y\) for every fixed \(\theta>1/2\) eventually.

At scale \(j\) draw uniformly from the shifts \(\pm iQ_j\) with \(1\le i\le m\) odd. There are \(2\lceil m/2\rceil\) choices. For \((n,Q_0)=1\) the target class \(n+Q_j\bmod 2Q_j\) is reduced, and every prime in this class within the clipped window gives a distinct allowed shift. Since \(Q_j\) is squarefree and even, \(\varphi(2Q_j)=2\varphi(Q_j)\) and every allowed shift is \(2\bmod4\). Restricting \(i\) to odd values halves the pool up to rounding, and the class modulo \(2Q_j\) halves the prime-count main term. The progression estimate in Theorem 2 has relative error \(O(L^{-1}+\sqrt X L^2/(m d_j))=O(L^{-1}+A^{-3})\) on windows of length at least \(R_j\), uniformly in \(j\) since \(d_j/d_0\to1\) uniformly. Consequently a draw hits \(n\) with probability at least \(b_j/2\) everywhere and at least \(b_j\) at distance \(\ge R_j\) from both ends, where \(b_j=(1-A^{-2})d_j/L\).

Allocate \(k_j=\lceil2z_j/b_j\rceil\) independent draws to scale \(j\). Choose \[\fitmath{Z=L/2+t_J+6A,\qquad z_j=t_{j-1}-t_j\quad(1\le j\le J),
 \qquad z_0=Z-\sum_{j=1}^J z_j>0 .}\] For a source at distance \(v\) from the nearer end, the mean number of hits is at least \(Z+\sum_{R_i\le v}z_i\). Its miss probability is at most the exponential of minus this lower bound. For \(v<R_J\) there are at most \(2R_J+2\) sources and the exponent is at least \(Z\). In the strip \(R_{j+1}\le v<R_j\) there are at most \(2R_j+2\) sources and the exponent is at least \(Z+t_j-t_J=L/2+t_j+6A\). Each of these \(J+1\) contributions to the expected misses is \(O(e^{-3A})\). For \(v\ge R_0\) the contribution is at most \((X+1)e^{-2Z}\). Their sum tends to zero. This covers every coprime source with targets in the block.

Uniformly in \(j\), \(1/b_j=e^{-\gamma}L/\log t_j+o(L/A^2)\). Also \(\log t_j=\log t_0-j\log2=A+O(\log A)\) and \(\sum_{j=1}^J jz_j\le2t_0\). Changing the smaller moduli in the cost sum to the largest one therefore costs \(O(Lt_0/A^2)=o(L^2/A^2)\). Including the \(O(J+1)\) integer roundings gives \[\fitmath{\sum_{j=0}^J k_j
 =\frac{2e^{-\gamma}L Z}{\log t_0}+o(L^2/A^2)
 =\frac{e^{-\gamma}L^2}{A-\log F}+o(L^2/A^2),}\] since \(t_J\le L/A^2\). For the identical-radius comparison choose \(t_0\) to be the optimizer in (2.2), the solution of \(t_0(\log t_0-1)=L/2\). This uses exactly its \(m\) and its largest primorial. Now \(F=L/t_0\sim2A\) and \(\log F=\log A+\log 2+o(1)\), giving the stated saving in the sufficient list size.

To get \(u\) distinct targets with \(1\le u=o(L)\), increase \(Z\) (and \(z_0\)) by \(2u\log(4eL/u)\). For independent hit indicators of total mean \(\mu>u\), the exponential moment gives \(\Pr(V<u)\le\exp(-\mu+u\log(e\mu/u))\), decreasing with \(\mu\). This follows by using \(\mathbb E e^{-sV}\le\exp(-\mu(1-e^{-s}))\) at \(s=\log(\mu/u)\). The new lower bounds on the means in all the strips and in the interior are at most \(2L\) eventually. Their increases absorb the tail term, so the sum of failure probabilities again tends to zero. The chance of a repeated shift anywhere is \(O((\sum k_j)^2/m)=o(1)\), since each draw has every atom of mass at most \(1/m\). Some list therefore supplies \(u\) different targets at every source. The additional cost is \(o(L^2/A)\) for \(u=o(L)\) and \(o(L^2/A^2)\) for \(u=\lfloor L/A^2\rfloor\).

\protect\phantomsection\label{structured-shifts}{}

\subsubsection*{Additive relations and fixed congruences}\label{additive-relations-and-fixed-congruences}

\textbf{Corollary (additive restrictions on a complete list).} For each fixed integer \(r\ge2\) the complete one-partner constructions in (2.1), (2.2), (2.4) and the unconditional corollary admit a \(B_r\) list at the same bounds. In such a list two sums of \(r\) elements agree only when their multisets agree, allowing repeated elements. The list may simultaneously be sum-free and contain no nonconstant three-term arithmetic progression.

Indeed the number \(k\) of independent draws is \(O(L^2)\) and the largest atom of any draw is \(O(1/m_{\min})\), where \(m_{\min}\) is the smallest pool size up to an absolute factor and \(m_{\min}\ge X^{1/2-o(1)}\). In any nontrivial equality collect repeated indices. If one index has nonzero coefficient, conditioning on the other draws specifies at most one value for it. All the indicated relations, including collisions between draws, therefore have total probability \(O_r(k^{2r}/m_{\min})=o(1)\). Each construction has miss probability bounded away from one by its displayed first-moment estimate, so an outcome meets both conditions. For a coefficient obtained by a diagonal choice of parameters, impose the condition at each fixed stage before taking that limit.

\textbf{Corollary (a prescribed shift class).} Fix an integer \(f\ge1\) and a residue \(b\bmod f\) divisible by every prime dividing \(f\). The complete one-partner lists may be chosen with \(h\equiv b\bmod f\). At a scale using a squarefree primorial \(w\) containing those primes, choose shifts \(h\) that are multiples of \(w\) in this residue, among \(0<|h|\le mw\). Write \(q=[w,f]\) for the least common multiple. The pool has \(2mw/q+O(1)\) elements; its targets for a coprime source \(n\) lie in one reduced class modulo \(q\). Since \(\varphi(q)/\varphi(w)=q/w\), the restriction divides the pool and the prime-count main term by the same factor. The fixed ratio \(q/w\le f\) costs only a fixed factor in the relative error, including the \(O_f(A^{-3})\) progression error for (2.4). The additive-relation argument still applies. A simultaneous condition \(h\equiv2\bmod4\) is available when it is compatible by the Chinese remainder theorem. In the unconditional proof test the exceptional conductor first at \([W,f]\) and, if necessary, delete from \(W\) the largest prime factor of that conductor. This prime eventually lies outside \(f\). Indeed it tends to infinity along deletions since the prime-power exponents in \([W,f]\) are bounded and any fixed real primitive character has a fixed zero-free neighborhood of one. The resulting modulus \([w,f]\) satisfies the same zero-free and size conditions.

The restriction on \(b\) is necessary for one fixed residue to serve every reduced source class. If \(\ell\mid f\) and \(\ell\nmid b\), any prime source \(p\equiv-b\bmod\ell\) would have \(p+h\) divisible by \(\ell\). On the ranges of the corresponding progression estimates this class occurs in every large block. In particular \(b=0\) allows each prime to retain its Frobenius element in any fixed finite abelian extension of \(\mathbb Q\), by taking \(f\) to be a cyclotomic conductor. More generally the target element is determined by the reduced class of \(p+b\).

\protect\phantomsection\label{complete-multiplicity}{}

\subsubsection*{The cost of many partners at every prime}\label{the-cost-of-many-partners-at-every-prime}

Use either original complete-cover construction with its pool of \(M=2m\) distinct shifts, write \(\alpha_0=1/2\) or \(17/30\) for the corresponding radius exponent, and put \(b=(e^\gamma+o(1))\log L/L\). Each coprime source has at least \(bM/2\) possible hits for the lower-bound parameter \(b\) in that construction. For the unconditional construction the thresholds in its diagonal choice can also enforce the stated asymptotic for \(b\). In both cases \(M=X^{\alpha_0+o(1)}\). For \(t\le X^\delta\) with fixed \(\delta<\alpha_0\), retain each candidate independently with probability \(q=12(L+t)/(bM)<1\). The number of partners of a source has mean \(\mu\ge6(L+t)\). Its probability of having fewer than \(t\) is at most \(\exp(t-(1-e^{-1})\mu)\) by the exponential moment at \(s=1\). Summing over at most \(X+1\) sources gives \(o(1)\). By Markov\textquotesingle s inequality the list has size at most \(2qM\) with probability at least \(1/2\), so a complete list of size \(O((L+t)L/\log L)\) exists. Conversely the sieve bound in Theorem 1 gives at most \(O_\theta(KY\log L/L^2)\) ordered prime pairs from any \(K\) such shifts. Complete coverage with \(t\) partners needs \(t|P|\gg_\theta tY/L\) pairs. The two orders agree for \(t\ge\lfloor L\rfloor\).

For \(1\le t=o(L)\) and either original radius, take \(k=\lceil 2z/b\rceil\) independent uniform draws with \(z=\log(8(R+1))+2t\log(4eL/t)\). Use the optimized estimate \(\Pr(V<t)\le\exp(-\mu+t\log(e\mu/t))\) at \(s=\log(\mu/t)\), as in the boundary-dependent construction. It decreases for \(\mu>t\). The means are at least \(z\) in the boundary strips and \(2z\) in the interior. Since \(2z\le4L\) eventually, these two failure probabilities are at most \((8(R+1))^{-1}\) and \((8(R+1))^{-2}\), respectively. There are at most \(2R+2\) boundary sources and \(X/R^2=o(1)\), so the total failure probability is at most \(1/4+o(1)\). The chance of any duplicate is \(O(k^2/M)=o(1)\). This gives \(t\) distinct partners at the original one-partner leading coefficient. In the unconditional diagonal construction the thresholds may be chosen for the prescribed function \(t\).

\protect\phantomsection\label{proof-missed-primes}{}

\subsubsection*{Counting missed primes under Dirichlet GRH}\label{counting-missed-primes-under-dirichlet-grh}

Fix the list \(\mathcal H\) in the proposition. We first construct a squarefree modulus \(Q\) and many reduced residue classes such that for every \(h\in\mathcal H\), each integer \(n\) in one of these classes satisfies \(\gcd(n+h,Q)>1\).

Draw \(k\) distinct primes successively and uniformly from \((L,8L]\). At each draw \(\ell\), choose a reduced residue \(a\bmod\ell\) uniformly. Call a shift \(h\) blocked once a chosen residue satisfies \(a+h\equiv0\bmod\ell\). The pool initially has \((7+o(1))L/A\) primes by the prime number theorem. At most \(k\le L/A\) have been used, and any nonzero \(|h|\le X\) has at most \(L/A\) prime factors greater than \(L\). Thus, conditional on the previous draws, at least half the available primes do not divide any one specified \(h\). Its chance of being blocked by the next draw is at least \(1/(16L)\).

Put \(B=16L\) and \(f(s)=s!/B^s\). With \(s\) shifts left and at least \(s\) draws available, the conditional chance of blocking them all is at least \(f(s)\). For the induction, \(f(0)=1\). Write \(d\) for the number newly blocked on the next draw, so \(\mathbb E d\ge s/B\). For \(1\le d\le s\) we have \(f(s-d)\ge d f(s-1)\) since each successive ratio \(f(j-1)/f(j)=B/j\) is at least two and \(2^{d-1}\ge d\). Retaining just the outcomes with \(d\ge1\), the induction gives a probability at least \(f(s-1)\mathbb E d\ge f(s)\). The estimate includes draws that block several shifts at once.

For any fixed ordered choice of the primes, the random residues give a uniform reduced class modulo their product by the Chinese remainder theorem. Averaging over the prime choices therefore supplies one \(Q\le(8L)^k\) for which the set \(C\) of reduced classes on which every shift is blocked has density \(\eta=|C|/\varphi(Q)\ge k!/B^k\). In particular \(\log Q\le\kappa L+O(L/A)\) and \(\log(1/\eta)=O_\kappa(L\log A/A)\), using \(k!\ge(k/e)^k\) for \(k\ge1\). For the empty list take \(Q=1\) and \(\eta=1\).

To count prime sources use the character expansion of \(\mathbf1_C\) on the reduced classes. Its normalized Fourier coefficients have principal term \(\eta\), squared sum \(\eta\) by Parseval, and absolute sum at most \(\sqrt{\eta\varphi(Q)}\). Uniformly in \(\chi\bmod Q\), Dirichlet GRH gives an error \(O(\sqrt X\log(QX))\) in the prime sum for \(\chi\) on \(I\). Hence the count of primes in \(C\) on this block is \[\fitmath{\eta\big(\operatorname{li}(X+Y)-\operatorname{li}(X)\big)
 + O\!\left(\sqrt X\log(QX)\sqrt{\eta\varphi(Q)}\right).}\] Relative to the main term the error is at most \(X^{(1+\kappa)/2-\theta+o(1)}=o(1)\). Every shifted value \(p+h\) for these primes has a divisor \(\ell\mid Q\). If the value is itself prime, it equals that \(\ell\), and \(p=\ell-h\) accounts for at most \(k^2\) sources over all choices of \(\ell,h\). This loss is negligible compared with \(\eta Y/L=X^{\theta-o(1)}\). The bounds depend only on \(X,\theta,\kappa\) and \(k\), so they hold for a list chosen after seeing the block. \hyperref[s-mv]{Montgomery--Vaughan, Theorem 13.7, (13.21)}

\protect\phantomsection\label{one-partner-arguments}{}

\subsubsection*{What the one-partner arguments establish}\label{what-the-one-partner-arguments-establish}

For a given list \(\mathcal H\) of nonzero even shifts of magnitude at most \(Y\), there is an exact divisibility test for complete in-block coverage. Put \(B=\prod_{h\in\mathcal H}\prod_{q\in P}(q-h)\). Each factor is positive, odd and at most \(3X\). If \(p\in P\) divides a factor, that factor equals \(p\), since the next positive odd multiple is \(3p>3X\). Thus \(v_p(B)\) counts the shifts taking \(p\) to a prime in \(I\), and complete coverage is equivalent to \(\prod_{p\in P}p\mid B\). The size estimate \(\log B\le|\mathcal H||P|\log(3X)\) bounds \(\sum_{p\in P}v_p(B)\log p\) from above. Individual valuations may vanish.

The modulus in the missed-prime proof can be forced to grow quickly. For \(z=L/4\) take \(W=\prod_{\ell\le z}\ell\) over primes and \(h_i=iW\) for \(1\le i\le k<z\). All these shifts have size at most \(X^{1/4+o(1)}\). On a reduced class modulo \(Q\), no \(\ell\mid Q\) with \(\ell\le z\) can divide a shifted value. Each \(\ell\mid Q\) larger than \(z\) can block at most one shift, since the \(iW\) are distinct modulo \(\ell\). Thus a class blocking all shifts needs \(\varphi(Q)\ge(z-1)^k\). The Parseval estimate above, compared with the main term, involves \(\sqrt X\,L\log(QX)\sqrt{\varphi(Q)/\eta}/Y\). Even at \(\eta=1\) this expression grows for \(k\ge(2\theta-1+\varepsilon)L/\log L\) with fixed \(\varepsilon>0\).

On the upper-bound side, consider \(k\) independent draws from one distribution on nonzero shifts of radius \(D\le Y\). Let \(\rho_p\) be the hit probability for \(p\) in one draw and let \(\bar\rho\) be its average over \(P\). The sieve bound of Theorem 1 gives \(\bar\rho\ll_\theta(\log L)/L\) whenever \(|P|\gg_\theta Y/L\). Indeed each shift hits at most \(O_\theta(Y\log L/L^2)\) primes, since the factors of \(F(|h|)\) from primes up to \(L\) contribute \(O(\log L)\) by Mertens and the at most \(L/\log L\) larger prime divisors contribute a bounded factor. Jensen\textquotesingle s inequality gives \[\fitmath{\mathbb E\,\#\{p\in P:p\text{ is missed}\}
 =\sum_{p\in P}(1-\rho_p)^k
 \ge |P|(1-\bar\rho)^k
 \ge |P|\exp(-O_\theta(k\log L/L)).}\] The same lower bound holds for independent draws with different distributions if every individual hit probability is at most \(1/2\), as in the nested construction. Apply \(\log(1-x)\ge-2x\) to each miss probability and then Jensen\textquotesingle s inequality to the exponential. For \(k=o(L^2/\log L)\) the expected missed count is at least \(X^{\theta-o(1)}\). This limits a proof by an expected count below one. A particular list could still cover every prime with fewer shifts.

\protect\phantomsection\label{one-list-many-starts}{}

\section*{One list for all starts in a dyadic range}\label{one-list-for-all-starts-in-a-dyadic-range}

\textbf{Proposition (one positive progression for all starts).} Write \(L_T=\log T\). Consider all real starts \(T\le x\le 2T\) and lengths \(D\le Y\le 2T\) for which \(I_x=(x,x+Y]\) contains at least \(\lambda Y/L_T\) primes, with \(\lambda>0\) fixed. Given \(t\ge1\) and \(0<\delta<1\), assume \(U=\delta D/(tL_T)\to\infty\). One positive progression, chosen before \(x\), gives at least \(t\) partners in the block to a fraction at least \(1-\delta\) of its primes, using \[\fitmath{K=\left(\frac{e^{-\gamma}}{\lambda}+o(1)\right)
             \frac{tL_T}{\delta\log\log U}}\] shifts of magnitude at most \(D\). For fixed \(\delta\), (1.2) gives the matching lower order even on a single power-length block satisfying the prime-count hypothesis.

Indeed, for \(W\) the largest primorial at most \(\sqrt U\), put \(d=W/\varphi(W)\) and take \[\fitmath{K=\left\lceil\frac{tL_T}{\lambda\delta d}
         \left(1-\frac{\varphi(W)}{\lambda U}\right)^{-1}\right\rceil .}\] Then \(KW=o(D)\) and \(d\sim e^\gamma\log\log U\). Partition \(I_x\) into \(\lceil Y/((K+1)W)\rceil\) half-open cells. In a fixed reduced class and cell, every pair of its primes differs by at most \(KW\). Except possibly for the last \(t\) of them, each has \(t\) forward partners using \(W,2W,\ldots,KW\). The number missed is at most \(t\varphi(W)\lceil Y/((K+1)W)\rceil\). Dividing by \(|I_x\cap\mathbb P|\ge\lambda Y/L_T\) bounds the missed fraction by \[\fitmath{\frac{tL_T}{\lambda(K+1)d}+\frac{t\varphi(W)L_T}{\lambda Y}\le\delta ,}\] using \(Y\ge D\) and the choice of \(K\).

\textbf{Corollary (finite radius per partner).} Suppose \(D/(tL_T)\to a>0\). With \(W=d=2\) and \(K=\lfloor D/2\rfloor\), one has \(2(K+1)>D\) for either parity of \(D\). The missed fraction is therefore at most \((tL_T/(\lambda D))(1+D/Y)\). For fixed \(0<c<1\) the minimum for fraction \(c\) on a power-length block is of order \(tL_T\) if \(a>2/(\lambda(1-c))\), or if \(D=o(Y)\) and \(a>1/(\lambda(1-c))\). The lower bound follows from (1.3) and the pair count in the proof of (1.2). If \(k=o(tL_T)\) with \(D\asymp tL_T\), then \(k\log(e+\log(2D/k))=o(tL_T)\). \hyperref[proof-several-partners-fixed-fraction]{Selected-shift inequality}

\textbf{Proposition (both signs in a complete common list).} Suppose one signed list of radius at most \(T\) works internally on every \((x,x+x^\theta]\), for fixed \(0<\theta\le 1\). The number of shifts of \textbf{each sign}, divided by \(L_T/\log L_T\), tends to infinity. Each prime \(T<p\le2T\) can be the first prime of a block by taking \(x=\max(T,p-1/2)\). Thus the positive shifts cover the dyad, allowing external targets. Every prime in \((T+T^\theta,2T+(2T)^\theta]\) can be the right endpoint by continuity of \(x+x^\theta\) and must have a negative shift. For \(\theta<1\) these primes include all but \(O(T^\theta+1)=o(T/L_T)\) potential sources of \((T,2T]\). For \(\theta=1\) they include the whole next dyad. The dyadic case of (3.1) therefore applies to both sign sublists.

\textbf{Proposition (a complete common list).} A common signed list of at most \((2e^{-\gamma}+o(1))L_T^2/\log L_T\) shifts suffices at radius \(T^{17/30+o(1)}\) for \(\theta>17/30\), and at radius \(T^{1/2+o(1)}\) under Dirichlet GRH for \(\theta>1/2\). Use the one-sided progression counts at scale \(T\) for primes \(p\in[T,4T]\). They are uniform for endpoints in \([T/2,5T]\) by the same estimates, with logarithms \(L_T+O(1)\). One random positive magnitude gives a hit with probability at least \(b=(1-o(1))e^\gamma\log L_T/L_T\) in each specified direction. With \(k=\lceil\log(16(T+1))/b\rceil\) independent magnitudes, the expected number of missed requirements over all \(p\) and both signs is less than one. Include both signs of each selected magnitude. For large \(T\) each block has length greater than twice the radius, so at least one whole direction stays in the block at every prime. In the unconditional case first take fixed exponent \(\alpha>17/30\) and then decrease \(\alpha\) along the uniform thresholds in the proof of the corollary. \hyperref[proof-of-theorem-2]{One-sided counts under Dirichlet GRH} · \hyperref[complete-coverage-on-the-dyadic-block]{Unconditional counts}

\protect\phantomsection\label{proof-density-one-budget}{}

\section*{Appendix A. Proof of the fixed-budget obstruction}\label{appendix-a-proof-of-the-fixed-budget-obstruction}

For (3.1) we construct a divisor weight \(Z\) whose second moment on all prime sources stays above its contribution on covered primes. A fourth-moment bound and Cauchy--Schwarz then give positive mass to the missed sources. The last subsection adapts the argument to the radius in Theorem 3.

\subsubsection*{Congruences of an arbitrary list}\label{congruences-of-an-arbitrary-list}

We first treat lists of size at most \(CL/\log L\). The final subsection allows the radius to vary and gives the budget \(CL/\log\log(D/L)\) when \(D/L\to\infty\). Write \(A=\log L\), \(k=\lfloor CL/A\rfloor\), and put \(z=L/4\), \(W=\prod_{\ell\le z}\ell\) over primes, \(d=W/\varphi(W)\), and \(b=d/L\). Write \(\mathbb E_x^*\) for the average over reduced classes modulo \(W\). Define \[
 m_J(x)=\#\{h\in J:(x+h,W)=1\},\qquad
 a_j=b^j\mathbb E_x^*\binom{m_J(x)}j\quad(j\ge0).                         \tag{A.1}
\] In particular \(a_0=1\), \(kb\to e^\gamma C\) by Mertens\textquotesingle{} product formula, and \[
 (j+1)a_{j+1}\le kb\,a_j,\qquad 0\le a_j\le (kb)^j/j!.                \tag{A.2}
\] These inequalities use the same \(x\) for every offset. They hold for lists with arbitrary congruence obstructions.

For a set \(E\) of distinct offsets let \(\nu_\ell(E)\) count its residues modulo \(\ell\) and let \(\mathfrak S(E)=\prod_\ell(1-\nu_\ell(E)/\ell)(1-1/\ell)^{-|E|}\). For every fixed \(j\), \[
 L^{-j}\sum_{\substack{S\subset J\\ |S|=j}}\mathfrak S(\{0\}\cup S)
      =(1+O_j(A^{-1}))a_j.                                             \tag{A.3}
\] Indeed the local product through \(z\) for a particular \(S\) is \(d^j\mathbb P_x^*((x+h,W)=1\ \forall h\in S)\). For \(E=\{0\}\cup S\) put \(\Delta(E)=\prod_{e<e'}|e-e'|\), with empty product one. The logarithm of the tail is \(O_j(\sum_{\ell>z}\ell^{-2}+\sum_{\ell>z,\ell\mid\Delta(E)}1/\ell)=O_j(1/A)\), since \(\log\Delta(E)\ll_j L\). For large \(X\) a vanishing local factor occurs below \(z\), where both expressions are already zero.

\subsubsection*{Divisor correlations with the source required to be prime}\label{divisor-correlations-with-the-source-required-to-be-prime}

Use \(\langle f\rangle=Y^{-1}\sum_{n\in I}f(n)\), and put \(\vartheta(n)=\mathbf1_{\mathbb P}(n)\log n\). For a smooth real \(F\) on the nonnegative orthant and a tuple of offsets define \[\fitmath{D_F(n;h_1,\ldots,h_m)=
 \sum_{d_i\mid n+h_i}\Big(\prod_i\mu(d_i)\Big)
 F(\log d_1/L,\ldots,\log d_m/L).}\] Functions have smooth compact extensions and vanish on the orthant when \(\sum v_i\) exceeds their support budget. A zero-dimensional function is a scalar. Fix \(0<\sigma<s_\theta\), where \(s_\theta=\theta-11/20\) for \(7/12<\theta\le3/5\) and \(s_\theta=\theta-1/2\) for \(3/5<\theta\le1\). For fixed functions \(F_r\) of total support budget less than \(\sigma\), let the divisor coordinates use \(j\) distinct nonzero shifts \(\mathcal S=\{h_1,\ldots,h_j\}\). Each can occur several times. Uniformly in their values in \([-D,D]\), \[
 \left\langle\vartheta\prod_r D_{F_r}\right\rangle
 =L^{-j}\left(\mathfrak S(\{0\}\cup\mathcal S)\,\mathcal K+
                  O(L^{-1/2}A^{O(1)})\right).                          \tag{A.4}
\] The constant \(\mathcal K\) depends only on the functions and the assignment of their coordinates to the \(j\) shifts. The error constants may also depend on \(\theta,\sigma\). Formula (A.4) holds on the whole block uniformly for \(1\le |h_i|\le X\) and on its right half with its own length as denominator. The prime-distribution input below controls both intervals. To prove a lower bound for misses with \(D>X/2\), use the right half throughout the deletion and moment argument. There \(n+h>Y/2>X^\tau\) for every shift, with \(\tau\) the individual support budget chosen below so that \(4\tau<\sigma\), as required in the deletion step, and the half contains \((1/2+o(1))|P|\) primes. For \(D\le X/2\) the full interval already has \(n+h>X/2\).

\textbf{Prime distribution on the prescribed block.} Write \(E_I(q)=\max_{(a,q)=1}|\sum_{n\in I,\ n\equiv a\bmod q}\vartheta(n)-Y/\varphi(q)|\). The short-interval Bombieri--Vinogradov estimates give \(\sum_{q\le X^\sigma}E_I(q)\ll_N YL^{-N}\) for every fixed \(N\). For \(7/12<\theta\le3/5\), Timofeev allows \(Q=y x^{-11/20-\delta}\) for every fixed \(\delta>0\) at \(y=x^\theta\). This gives every exponent strictly below \(\theta-11/20\) and improves the Huxley--Iwaniec level \(3\theta-7/4\) when \(\theta<3/5\). For \(\theta>3/5\), Perelli, Pintz and Salerno allow \(\theta-1/2\) with a logarithmic loss at the upper modulus limit. Our choice of \(\sigma\) leaves a fixed margin in each case. The bound at \(\theta=1\) also follows by subtracting two dyadic-scale endpoint estimates from the ordinary Bombieri--Vinogradov theorem. Removing higher prime powers costs \(O(X^{1/2+\sigma}L^2)\) in the sum. Counting integers in a class and using \(q/\varphi(q)\ll L\) give \(E_I(q)\ll YL/q\). Thus Cauchy--Schwarz and \(\sum_{q\le X^\sigma}\mu^2(q)B^{2\omega(q)}/q\ll_B L^{O_B(1)}\) give, for fixed \(B,N\), \[
 \sum_{q\le X^\sigma}\mu^2(q)B^{\omega(q)}E_I(q)\ll_{B,N}YL^{-N}.    \tag{A.5}
\] \hyperref[s-hi-short]{Huxley and Iwaniec} · \hyperref[s-pps]{Perelli, Pintz and Salerno, pp. 529--531} · \hyperref[s-timofeev]{Timofeev, pp. 315--316}

Expanding the divisor sums gives squarefree least common modulus \(q\le\prod d_i\le X^\sigma\). Incompatible congruences give zero. A nonreduced residue gives no prime \(n\), since \(n>q\). Every compatible reduced class has normalized density \(1/\varphi(q)\) up to \(E_I(q)/Y\). With \(m\) divisor coordinates there are at most \((2^m)^{\omega(q)}\) assignments for each \(q\). Hence (A.5) replaces the prime average by the exact divisor density sum with error \(O_N(L^{-N})\). For \(m=0\) this also gives \(\langle\vartheta\rangle=1+O_N(L^{-N})\).

\textbf{Evaluation for polynomial-sized shifts.} Fourier inversion on a compact extension of \(e^{\sum v_i}F_r(\mathbf v)\) writes \(F_r\) as an integral of \(\exp(-\sum_c u_c v_c)\) against a Schwartz function, with \(u_c=1+i y_c\). Put \(s_c=u_c/L\), \(s_B=\sum_{c\in B}s_c\). For a prime \(\ell\), a nonempty set \(B\) of coordinates is allowed if their shifts agree modulo \(\ell\) in a nonzero class. The exact local factor and a comparison factor are \[\fitmath{E_\ell(\mathbf s)=1+\frac1{\ell-1}\sum_{B\ {\rm allowed}}
                 (-1)^{|B|}\ell^{-s_B},\qquad
 V_\ell(\mathbf s)=\prod_{i=1}^j\prod_{\emptyset\ne B\subseteq U_i}
                 (1-\ell^{-1-s_B})^{(-1)^{|B|+1}},}\] where \(U_i\) is the set of \textbf{all} coordinates at the same integer shift \(h_i\). The absolute density sum inside the integrals is at most \(\prod_\ell(1+O_m(\ell^{-1-1/L}))\ll_m L^{O_m(1)}\). This justifies the exchange of integral and sum after Fourier inversion and makes \(\max|y_c|>\sqrt L\) negligible to every inverse power of \(L\).

Write \(H_\ell=E_\ell/V_\ell\). At zero \(V_\ell(0)=(1-1/\ell)^j\). Summing signs in each allowed residue gives \(E_\ell(0)=1-(\nu_\ell(\{0\}\cup\mathcal S)-1)/(\ell-1)\). Consequently \(\prod H_\ell(0)=\mathfrak S(\{0\}\cup\mathcal S)\), including zero factors. We need an additive error uniform in the offsets. For \(\ell\nmid\Delta(\{0\}\cup\mathcal S)\), the first-order terms in \(1/\ell\) match as polynomials in the variables \(\ell^{-s_c}\). Hence \(H_\ell=1+O_m(\ell^{-2})\) and \(\partial_{s_c}H_\ell=O_m((\log\ell)/\ell^2)\) when \(\Re s_c\ge0\). To see this, expand the finitely many factors of \(V_\ell^{\pm1}\) to first order on \(|\ell^{-s_c}|\le1\). Their denominators are bounded below by \(1-1/\ell\), and the differentiated remainders in these variables are also \(O_m(\ell^{-2})\). At primes dividing \(\Delta\) the corresponding bounds are \(|H_\ell|\le\exp(O_m(1/\ell))\) and \(O_m((\log\ell)/\ell)\) for the derivative.

Split these last primes at \(L^2\). The estimates \(\sum_{\ell\le L^2}(\log\ell)/\ell\ll A\) and \(\sum_{\ell\le L^2}1/\ell\le\log A+O(1)\), together with \(\sum_{\ell\mid\Delta,\ \ell>L^2}(\log\ell)/\ell\le L^{-2}\log\Delta\ll_m L^{-1}\), bound every partial product of the \(H_\ell\)\textquotesingle s by \(A^{O_m(1)}\). Telescoping the products along the segment from zero to \(\mathbf s\) now gives, on the retained frequencies, \[\fitmath{\prod_\ell H_\ell(\mathbf s)=\mathfrak S(\{0\}\cup\mathcal S)
                         +O_m(L^{-1/2}A^{O_m(1)}).}\] The estimate uses only \(\log\Delta\ll_m L\) and applies also when \(\mathfrak S=0\).

Finally \(\prod_\ell V_\ell=\prod_{i,B}\zeta(1+s_B)^{(-1)^{|B|}}\). The simple pole at one gives this product as \[\fitmath{L^{-j}(1+O_m(L^{-1/2}))\prod_{i=1}^j
       \prod_{\emptyset\ne B\subseteq U_i}
       \left(\sum_{c\in B}u_c\right)^{(-1)^{|B|+1}}}\] on the same frequencies. Each denominator has positive real part before taking its reciprocal, so the remaining kernel grows at most polynomially in the frequencies. Integrating it against the Fourier transforms gives \(\mathcal K\) and proves (A.4).

In the second moments used below each \(U_i\) has size one or two. Its kernel is \(u_c\) for a singleton and \(u_cu_{c'}/(u_c+u_{c'})\) for a pair. Represent the reciprocal as \(\int_0^\infty e^{-(u_c+u_{c'})v}\,dv\). Fourier inversion then takes one signed derivative in every coordinate, evaluates singleton coordinates at zero, and integrates each paired coordinate at a shared \(v\). Schwartz decay justifies differentiation and integration. For higher multiplicities only the finiteness of \(\mathcal K\) is needed. \hyperref[s-large-gaps]{OpenAI, Proposition 5.1 and §5.2}

\subsubsection*{What happens to the weight on a covered prime}\label{what-happens-to-the-weight-on-a-covered-prime}

Take \(\sigma=\min(1/100,s_\theta/2)\) and \(\tau=\min(1/1000,\sigma/8)\), so \(4\tau<\sigma\). Let \(J_0\) be a fixed positive integer. For \(1\le j\le J_0\), let \(f_j\) be real, symmetric, smooth and compactly supported inside \(t_i>0,\ \sum t_i<\tau\). Set \(F_j(\mathbf t)=\int_{v_i\ge t_i} f_j(\mathbf v)\,d\mathbf v\), and take \(F_0=f_0=1,\ F_{J_0+1}=f_{J_0+1}=0\). These cumulative integrals admit smooth compact extensions by cutting off negative coordinates away from the orthant. Set \[\fitmath{Z(n)=\sum_{j=0}^{J_0}\sum_{\substack{S\subset J\\ |S|=j}}D_{F_j}(n;S),
 \qquad V(n)=\sum_{h\in J}\mathbf1_{\mathbb P}(n+h).}\] Choose a smooth real \(G\) with \(G(0)=1\), compactly supported on the orthant below \(\tau\), and put \(c_G=\int_0^\infty |G'|^2\). Write \((Tf_{j+1})(\mathbf v)=\int_0^\infty f_{j+1}(\mathbf v,u)\,du\). For fixed \(J_0\) and fixed functions we have the uniform estimates \[
 \begin{aligned}
 \langle\vartheta Z^2\rangle
  &=\sum_{j=0}^{J_0} a_j\|f_j\|_2^2+o(1),\\
 \langle\vartheta V Z^2\rangle
  &\le c_G\sum_{j=0}^{J_0}(j+1)a_{j+1}\|f_j+Tf_{j+1}\|_2^2+o(1),\\
 \langle\vartheta Z^4\rangle &\ll_{C,J_0,f}1.
 \end{aligned}                                                          \tag{A.6}
\] To prove the first line, expand the square. If the two subsets differ, a shift occurring once evaluates a derivative \(f_j\) on a coordinate face where it vanishes. Equal subsets of size \(j\) give \(\|f_j\|_2^2\) by (A.4). Equation (A.3) supplies their coefficient.

For the second line, fix \(a\in J\). Whenever \(n+a\) is prime it exceeds \(X^\tau\), so only divisor \(1\) can occur at \(a\). Pair each subset of \(J\setminus\{a\}\) with the subset obtained by adjoining \(a\). On that prime event \(Z\) agrees exactly with \(\widetilde Z^{(a)}\) on the reduced list, built from \(\widetilde F_j=F_j+F_{j+1}(\cdot,0)\), with complete signed derivatives \(f_j+Tf_{j+1}\). Moreover \(D_G(n;a)=1\) on the event. Thus everywhere \[\fitmath{\mathbf1_{\mathbb P}(n+a)Z(n)^2
       \le D_G(n;a)^2\,\widetilde Z^{(a)}(n)^2 .}\] On expanding the right side the only surviving main terms use equal subsets away from \(a\). The distinct coordinate at \(a\) occurs twice and integrates to \(c_G\). A subset of size \(j+1\) has \(j+1\) choices of the distinguished element \(a\). This gives exactly the coefficient in (A.6). The total support budget is at most \(4\tau\), with only one genuine prime mark, at \(n\).

For the fourth moment expand over four subsets. In each equality pattern with \(j\le4J_0\) distinct shifts, every \(j\)-subset occurs with bounded multiplicity depending only on \(J_0\). Its main terms in absolute value sum to \(O_{J_0,f}(a_j)\) by (A.3) and (A.4). In each of the three estimates at most \(O_{J_0}(k^j)\) assignments multiply the uniform error \(L^{-j-1/2}A^{O_{J_0}(1)}\), which tends to zero after summation. There are finitely many patterns. Applying (A.2) to all \(j\le4J_0\) proves the last line of (A.6).

\subsubsection*{Cancellation uniform in the list}\label{cancellation-uniform-in-the-list}

Fix \(\Lambda=8(1+e^\gamma C)\) and \(0<\beta_0<\rho_0<\tau\). Choose a smooth cutoff \(0\le\chi\le1\) equal to one on \([0,\beta_0]\) and zero from \(\rho_0\) onwards. Choose a nonnegative \(g\in C_c^\infty((0,\infty))\) satisfying \[\fitmath{\int g^2=1,\qquad \int g=\sqrt\Lambda,\qquad \int u g(u)^2\,du<\beta_0/2 .}\] For existence take a smooth truncation of \(1/u\) to \([1,R]\), equal to \(1/u\) on \([2,R/2]\), between zero and \(1/u\) elsewhere. After normalizing in \(L^2\) it has integral \(\asymp\log R\) and first \(g^2\)-moment \(O(\log R)\). Replacing this normalized function \(g_0(u)\) by \(d_0^{-1/2}g_0(u/d_0)\) with \(d_0=\Lambda/(\int g_0)^2\) gives the required integral and first moment \(O(\Lambda/\log R)\). Fix \(R\) sufficiently large before choosing \(J_0\).

Let \(w_{J_0}(u)=J_0 g(J_0u)/\sqrt\Lambda\). Then \(\int w_{J_0}=1\) and \(M=\int w_{J_0}^2=J_0/\Lambda\). Choose the family \[\fitmath{f_j(\mathbf t)=(-1)^j\chi(t_1+\cdots+t_j)\prod_i w_{J_0}(t_i),
           \qquad 0\le j\le J_0 .}\] For \(j<J_0\), the signed deletion derivative equals \((-1)^j\prod_i w_{J_0}(t_i)\) times \(\chi(\sum t_i)-\int w_{J_0}(u)\chi(\sum t_i+u)\,du\). This bracket has absolute value at most \(B/J_0\), with \(B=\|\chi'\|_\infty\int u g(u)\,du/\sqrt\Lambda\) independent of \(J_0\) and \(j\). On the other hand, under the probability density \(\prod_i w_{J_0}(t_i)^2/M^j\), the expected sum of the \(j\) coordinates is at most \(\beta_0/2\) for \(j\le J_0\). Markov\textquotesingle s inequality gives mass at least \(1/2\) where \(\chi=1\). Thus \[
 \tfrac12 M^j\le\|f_j\|_2^2\le M^j,\qquad
 \|f_j+Tf_{j+1}\|_2^2\le B^2 M^j/J_0^2\quad(j<J_0).                      \tag{A.7}
\] For \(j=J_0\) use the upper bound \(M^{J_0}\).

Put \(H_*=\sum_{j=0}^{J_0} a_j M^j\ge1\). By (A.2), for \(j+1\ge J_0/2\) and all sufficiently large \(X\), \[\fitmath{a_{j+1}M^{j+1}\le\frac{kbJ_0}{\Lambda(j+1)}a_jM^j
                       \le\tfrac12 a_jM^j .}\] In particular \(a_{J_0}M^{J_0}\le 2^{-\lfloor J_0/2\rfloor}H_*\), also when some coefficients vanish. Equations (A.6) and (A.7) give \[
 \langle\vartheta Z^2\rangle\ge H_*/2-o(1),\qquad
 \langle\vartheta V Z^2\rangle
 \le c_G kb\,H_*\big(B^2/J_0^2+2^{-\lfloor J_0/2\rfloor}\big)+o(1).        \tag{A.8}
\] Choose \(J_0\) so large that the coefficient of \(H_*\) in the second bound is at most \(1/8\) for all large \(X\). All functions and dimensions are now fixed in terms of \(C\) and \(\theta\). In particular the fourth moment in (A.6) is at most some \(B_C<\infty\), uniformly over every list and prescribed block once \(X\) is sufficiently large.

Since \(\mathbf1_{V=0}\ge1-V\), (A.8) yields \(\langle\vartheta\mathbf1_{V=0}Z^2\rangle\ge1/4\). Cauchy--Schwarz under the source-prime measure gives \[\fitmath{\langle\vartheta\mathbf1_{V=0}\rangle
   \ge \frac{\langle\vartheta\mathbf1_{V=0} Z^2\rangle^2}
            {\langle\vartheta Z^4\rangle}
   \ge (16B_C)^{-1}.}\] Finally \(\log p/L\to1\) uniformly, and (A.5) at \(q=1\) gives the asymptotic prime count for the source interval. This proves the positive missed fraction for \(|J|\le CL/A\) throughout \(D\le X\), for example with \(\delta=(64B_C)^{-1}\) when \(X\) is sufficiently large, including the loss from restricting to half the block. No average over the choices of \(J\) or the start \(X\) occurs.

\protect\phantomsection\label{all-shift-radii}{}

\subsubsection*{The dependence on the shift radius}\label{the-dependence-on-the-shift-radius}

First let \(L^2\le D\le X\). In (A.1) take \(z=(\log D)/4\) and \(k=\lfloor CL/g\rfloor\), where \(g=\log\log(D/L)\). Since \(\log(D/L)\ge(\log D)/2\), we have \(\log z=g+O(1)\) and \(kb=e^\gamma C+o(1)\). At each fixed order \(j\), \(\log\Delta(\{0\}\cup S)\ll_j\log D\), so the relative tail error in (A.3) is \(O_j(1/\log z)=o(1)\). Equation (A.4) is uniform through \(D=X\). Its additive errors still sum to \(o(1)\) because \(k=O_C(L)\). The recurrences (A.2) and (A.6)--(A.8) now give (3.1) at the stated budget.

For \(D\le L^2\) take \(z=\log L\), \(W=\prod_{\ell\le z}\ell=L^{1+o(1)}\), \(d=W/\varphi(W)\) and \(b=d/L\). In a reduced source class \(a\bmod W\) keep the \(m_a\) shifts with \((a+h,W)=1\). Every discarded shift has composite target throughout that class, since \(p+h>X-L^2>z\). The exact mean of the surviving count satisfies \[\fitmath{b\,\mathbb E_a^*m_a
   =L^{-1}\sum_{h\in J}d\,\mathbb P_a^*((a+h,W)=1)
   \le \frac{2}{L}\sum_{h\in J}F(|h|).}\] The factor in each summand is zero for odd \(h\) and equals the truncated two-shift singular series for even \(h\). Its factors at odd primes give the displayed upper bound. For \(D/L\to\infty\) and \(K=|J|\le CL/g\), the selected-shift estimate (1.3) gives \(K\log(e+\log(2D/K))=O_C(L)\) by monotonicity, with the empty list immediate. For \(D\le M L\) and an arbitrary list, the divisor expansion gives \(\sum_{h\in J}F(|h|)\le2\sum_{n\le D}F(n)\ll D\). In either case at least half the reduced classes have \(b m_a\le C_0\) for a fixed \(C_0\) depending only on the relevant budget or radius constant.

Fix such a class and average on it with weight \(\varphi(W)\vartheta(n)/Y\). For a fixed product of divisor sums using \(j\) distinct surviving shifts and total support budget below a fixed \(\sigma<s_\theta\), its mean is \[
 b^j\bigl(\mathcal K+o(1)\bigr).                                           \tag{A.9}
\] The error is uniform over the selected classes and shifts. Indeed all divisor moduli \(q\) are coprime to \(W\). In the expansion leading to (A.4), a compatible reduced class modulo \(qW\) has main contribution \(\varphi(W)/\varphi(qW)=1/\varphi(q)\). Choose \(\sigma<\sigma'<s_\theta\). Since \(qW\le X^{\sigma'}\), (A.5) bounds the weighted total error by \(O_N(L^{-N})\) for every fixed \(N\), absorbing \(\varphi(W)=L^{1+o(1)}\) in the saving. Least common moduli \(qW\) are squarefree and distinct as \(q\) varies. At \(\ell\mid W\) replace \(E_\ell\) by \(1\) in (A.4). At zero the quotient product is then \(d^j\) times the singular-series tail over \(\ell>z\). This tail is \(1+O_j(1/\log z)\) because \(\log\Delta(\{0\}\cup S)\ll_j\log L\). The factors \(1/V_\ell\) at \(\ell\mid W\) obey the same small-prime product and derivative bounds as the exceptional factors in (A.4), since \(\sum_{\ell\mid W}(\log\ell)/\ell=O(\log z)\). The Fourier and zeta calculation therefore gives (A.9), with the coefficient \(\mathcal K\) from (A.4) for that repetition pattern. The factor \(b^j\) is common to all patterns using \(j\) distinct shifts.

In (A.6) the class coefficients are now \(a_j=b^j\binom{m_a}{j}\), so \((j+1)a_{j+1}\le C_0a_j\) and \(a_0=1\). After summation the errors in (A.9) are \(o(1)\) at every fixed order because \(m_a^j b^j\le C_0^j\). Apply (A.7)--(A.8) with \(\Lambda=8(1+C_0)\) and the dimension chosen in terms of \(C_0,\theta\) before taking \(X\to\infty\). This gives positive missed mass uniformly in each selected class. Each class has prime weight \(1+o(1)\) in this normalization by (A.5) at modulus \(W\). Summing over at least half the reduced classes and using \(|P|\sim Y/L\) gives a positive missed fraction of all the prime sources on the block. This proves both remaining radius assertions of Theorem 3.

\protect\phantomsection\label{quantitative-shift-budgets}{}

\section*{Appendix B. Quantitative budgets on the three-quarter block}\label{appendix-b-quantitative-budgets-on-the-three-quarter-block}

\subsubsection*{Prime counts averaged over the reduced classes}\label{prime-counts-averaged-over-the-reduced-classes}

In this appendix \(\theta=3/4\), \(A=\log L\), \(37/100<\eta<3/4\) and \(H=\lfloor X^\eta\rfloor\) denotes the allowed shift radius. In (3.2) this exponent is written \(\beta\). Put \(U_X=(L/A)^{1/3}\). We first establish (B.2) for \(1\le v\le U_X\), with a decay constant independent of \(v\).

Put \(t_w=L/(A^2(1+v))\). Take the largest primorial \(\widetilde W\le e^{t_w}\). If a primitive conductor dividing \(\widetilde W\) gives the possible exceptional real zero within \(1/(13\log(3\widetilde W))\) of one, delete its largest prime factor from \(\widetilde W\), obtaining \(w\). Otherwise put \(w=\widetilde W\). The removed prime tends to infinity along any sequence of deletions, since a bounded largest prime would leave only finitely many squarefree conductors. The prime number theorem and Mertens\textquotesingle{} formula give \[\fitmath{\log w\sim t_w,\qquad d_w=w/\varphi(w)\sim e^\gamma\log(L/v).}\] Here \(\log t_w=A-\log(1+v)-2\log A\) and \(\log(L/v)\ge(2/3+o(1))A\). For the nontrivial zeros of characters modulo \(w\) up to any fixed polynomial height, the zero-free region gives \[
 (1-\Re\rho)L\gg B_X,\qquad
 B_X=\min\{A^2(1+v),U_X\},\qquad B_X/A\longrightarrow\infty.
 \tag{B.1}
\] At height \(T=X^{O(1)}\), (2.4) of Thorner and Zaman gives width \[\gg(\log \widetilde W+\allowbreak(\log(3T))^{2/3}(\log\log(3T))^{1/3})^{-1}\] for the product modulo \(\widetilde W\), apart from its possible exceptional real zero. Every character modulo \(w\) induces one modulo \(\widetilde W\). A deleted conductor no longer divides \(w\). An exceptional real zero outside the deletion window already has \((1-\beta)L\gg L/\log(3\widetilde W)\gg B_X\). This is the deletion argument of the \hyperref[modified-primorial]{modified-primorial lemma}. \hyperref[s-tz]{Thorner--Zaman, (2.4) and §1.1}

For \(0\le\psi\le1\) smooth, supported in \((0,1)\), take \(\psi=1\) on \([1/A,1-1/A]\) and \(\|\psi^{(j)}\|_\infty\ll_j A^j\). Write \(m_\psi=\int\psi=1-O(1/A)\) and \[\fitmath{S_a(x)=\sum_{n\equiv a\bmod w}\Lambda(n)\psi((n-x)/H).}\] For any interval \(J\subset[X/2,3X]\) of length between \(Y\) and \(2Y\), \[
 \frac{1}{\varphi(w)Y}\sum_{a\bmod w}^{*}\int_J
 \left|\frac{\varphi(w)}{H}S_a(x)-m_\psi\right|^2\,dx
 \ll_\eta e^{-c_\eta B_X}                                      \tag{B.2}
\] for some \(c_\eta>0\). The star runs over reduced classes. We give the dependence on the growing conductor since the cited Goldbach prime-window theorem is stated for each fixed modulus.

Character orthogonality makes the left side the \textbf{sum} of the normalized squared norms of \(S_\chi(x)/H-\mathbf1_{\chi=\chi_0}m_\psi\), where \(S_\chi\) has weight \(\chi(n)\). Replacing an induced character by its primitive character changes its sum by \(O(\omega(w)L)\) from powers of primes dividing \(w\). The squared errors summed over the characters are negligible since \(w=X^{o(1)}\).

Choose \(\max(0.62,1-\eta)<u<0.63\), \(T=X^u\), and put \(D_0=X/Y=X^{1/4}\). The smooth explicit formula for each primitive character has zero terms \(-H\int_0^1\psi(z)(x+Hz)^{\rho-1}\,dz\). It follows by Mellin inversion and shifting past the pole and zeros of \(-L'/L\). Trivial zeros contribute \(O(H/X)\). After division by \(H\), integration by parts \(j\) times bounds the tail \(|\Im\rho|>T\) by \(O_j(TL^{O(1)}(C_j AX/(HT))^j)\), using \(O(\log(w(2+|t|)))\) zeros per unit of height. Since \(AX/(HT)=X^{1-\eta-u+o(1)}\) and \(u>1-\eta\), a sufficiently large fixed \(j\) makes this \(O(X^{-2})\). Jensen\textquotesingle s inequality reduces the remaining norm to integrals over translates of \(J\). For a family of zeros of one character with \(s\le\Re\rho\le s+\omega\), direct integration gives \[
 Y^{-1}\int_J\left|\sum_\rho x^{\rho-1}\right|^2 dx
 \ll L X^{-2(1-s)+2\omega} n_\chi m_\chi .                         \tag{B.3}
\] Here \(n_\chi\) is the number of family members and \(m_\chi\) is the largest number in an ordinate interval of length \(D_0\). Writing \(t_\rho=\Im\rho\), the integral for two zeros supplies \(\min(1,O(D_0/|t_\rho-t_{\rho'}|))\), with value one on ties. \hyperref[s-small-summands]{Goldbach Appendix A, zero-count inequality}

\protect\phantomsection\label{compact-detector-counts}{}

\textbf{Lemma B.1 (two counts at one detecting length).} Fix \(0.62<u<0.63\) and \(c_0,\delta_0>0\) with \(1/2+c_0<1-\delta_0\). Put \(T=X^u\), \(V=X^{u/2}\) and \(Z=X^z\) for fixed sufficiently small \(z>0\). For a primitive \(\chi\) of conductor \(q\mid w\), fix one dyadic \(N\) with \(Z/2\le N\le VL^2\) and coefficients \(|a_n|\le\tau(n)\), where \(\tau(n)\) is the divisor function. Among zeros \(\rho\) of this character with \(|\Im\rho|\le T\) and \(\Re\rho\ge s\), retain those satisfying \[\fitmath{\left|\sum_{N<n\le2N} a_n n^{-\rho}\right|\ge c_1/L}\] for a fixed \(c_1>0\). If \(n_\chi\) counts the retained zeros and \(m_\chi\) is their largest count on any ordinate interval of length \(X^{1/4}\), then for \(1/2+c_0\le s\le1-\delta_0\), \[
 n_\chi m_\chi\ll X^{2(1-s)-\delta_*}.                         \tag{B.3a}
\] Here \(\delta_*>0\) depends only on \(u,c_0,\delta_0\). The estimate is uniform in \(q\mid w\), the coefficients, the interval center and \(N\), for fixed \(z,c_1\).

\textbf{Proof.} Write \(\nu=\log N/L\). Expand \((n/N)^{-\Re\rho}\) in powers of \(\log(n/N)\) through order \(\lceil L\rceil\). The Taylor coefficients have bounded absolute sum, so one of the \(O(L)\) resulting polynomials has size \(\gg N^s/L\) at \(\Im\rho\). At fixed power \(k\) its coefficients are bounded by the \(2k\)-fold divisor function. After dyadic subdivision and division by \(X^{o(1)}\) this gives coefficients of modulus at most one, length \(\asymp_k N^k\) and threshold at least \((N^k)^sX^{-o(1)}\). The unit-interval zero count gives \(O(\log(q(2+T)))\) one-separated sets. Translating the ordinate interval multiplies the coefficients by phases. Thus the same estimates apply at height exponents \(\xi=u,1/4\). With \(y=k\nu\), the count at either height is at most \(X^{Q_\xi+o(1)}\), where \(Q_\xi\) is the minimum of \(\xi\) and the available values of \[\fitmath{\max\!\left\{2(1-s)y,
 \min\!\left\{\xi+(1-2s)y,\ \xi+(4-6s)y,\
       \max\!\left((18/5-4s)y,\xi+(12/5-4s)y\right)\right\}\right\}.}\] These are the discrete mean value, Montgomery--Halász--Huxley and Guth--Maynard bounds. Each height may choose its own power of the same original polynomial. \hyperref[s-guth-maynard]{Guth--Maynard, Theorem 1.1 and (1.1)} · \hyperref[s-small-summands]{Companion Appendix A, (A.3)--(A.4)}

For \(\nu\le1/50\) take \(k=\lceil\xi/\nu\rceil\). The exponent sum is at most \(2(1-s)(u+1/4+2/50)<2(1-s)\), with \(k\) bounded in terms of \(z\). For \(1/50\le\nu\le u/2\) the companion\textquotesingle s polynomial-only certificate takes \(1\le k\le36\). Outside \([0.69,0.71]\times[0.17,0.18]\) in \((s,\nu)\) its 513 rectangles give \(Q_{0.63}+Q_{1/4}\le(2-10^{-4})(1-s)\), and \(Q_u\le Q_{0.63}\). Inside the rectangle Table 5 bounds the sum by expressions \(1/4+u A_i/B_i\), with \(A_i/B_i>0\) and nonnegative margins at \(u=0.63\). At fixed \(u<0.63\) each margin is strictly positive. Compactness and continuity give a uniform saving on the stated strip, including the \(O(\log L/L)\) extension past \(\nu=u/2\). At \(\eta=0.3701\) one can instead take \(u=62991/100000\) and use the 586-rectangle certificate across the whole range \(1/50\le\nu\le u/2\). This proves (B.3a). \hyperref[s-small-summands]{Companion Appendix A, ``The limiting three-quarter cutoff'' and Table 5}

\textbf{Application to the compact strip.} For a zero \(\rho\) with \(|\Im\rho|\ge L^2\), use the mollifier \(M_Z(s')=\sum_{r\le Z}\mu(r)\chi(r)r^{-s'}\) and write \(c_\chi(n)=\chi(n)\sum_{r\mid n,\,r\le Z}\mu(r)\). Mellin inversion gives \[\fitmath{\sum_{n\ge1}c_\chi(n)n^{-\rho}e^{-n/V}
 =\frac{1}{2\pi i}\int_{(2)} L(\rho+s',\chi)M_Z(\rho+s')\Gamma(s')V^{s'}\,ds'.}\] Shift to \(\Re(\rho+s')=1/2\). The coefficient \(c_\chi(n)\) vanishes for \(2\le n\le Z\) and is bounded by \(\tau(n)\). The residue at \(s'=0\) vanishes at \(\rho\), the possible principal pole is negligible by gamma decay, and the exponential tail past \(VL^2\) is negligible. The term \(n=1\) then forces either a dyadic sum with coefficients \(a_n=e^{-n/V}c_\chi(n)\) and modulus \(\gg L^{-1}\) or a shifted integral of size \(\gg1\). Assign each polynomial zero to one such \(N\) and apply (B.3a) in (B.3) to each of the \(O(L)\) families. Ordinates below \(L^2\) in absolute value contribute only \(L^{O(1)}\) zeros per character. \hyperref[s-small-summands]{Companion Appendix A, Mellin identity and integral counts}

For the integral family set \(V=X^{u/2}\) and use the Goldbach argument\textquotesingle s mollifier of length \(X^z\), with \(z>0\) sufficiently small. The critical-line fourth moment on the full height range is \(\ll_\epsilon X^\epsilon(T+qT)\). The second moment on any interval of length \(D_0\) in that range is \(\ll_\epsilon X^\epsilon(D_0+(qT)^{1/2})\). For the second bound use the approximate functional equation for \(L\), and for the fourth use the one for \(L^2\), with coefficients \(\chi(n)\tau(n)\). At dyadic height \(T_0\) the respective lengths are at most \(X^{\epsilon'}(q(2+T_0))^{1/2}\) and \(X^{\epsilon'}q(2+T_0)\). The smooth weights have dyadic total variation \(O_{\epsilon'}(X^{\epsilon'})\) by the gamma-ratio bounds, uniformly in the two character parities. Partial summation and the mean-value bound for maximal partial sums cost a power of \(L\) times interval length plus polynomial length, multiplied by the squared coefficient sum. The latter is \(\ll L^4\) for both normalizations. Dyadic subdivision, the dual sums and the bounded-height principal polar term preserve the stated bounds. For \(Z=X^z\), the detector contributes \(Z^2 V^{-4(s-1/2)}\) to the global fourth-moment count and \(Z V^{-2(s-1/2)}\) to the translated second-moment count, up to powers of \(L\). Since \(D_0\le\sqrt T\) their product satisfies \[\fitmath{n_\chi m_\chi\ll_\epsilon
 X^\epsilon Z^3 V^{-6(s-1/2)}(T+qT)(D_0+\sqrt{qT})
 \ll_\epsilon q^{3/2} X^{3u(1-s)+3z+\epsilon}.}\] Here \(u\) is fixed and \(2-3u>0\). First take \(z,\epsilon\) small compared with \((2-3u)\delta_0\), then choose the strip width small compared with the resulting margin. \hyperref[s-small-summands]{Goldbach integral-count proof} · \hyperref[s-iwaniec-kowalski]{Iwaniec--Kowalski, Theorem 5.3 and Proposition 5.4}

Summing the compact-strip bounds costs at most \(\varphi(w)w^{3/2}\le w^{5/2}=X^{o(1)}\). The fixed power saving absorbs this cost. Zeros with \(\Re\rho\le1/2+c_0\) cost \(O(X^{-1+2c_0+u+1/4+o(1)})\) in the summed square by the unit-interval zero count, so choose \(2c_0<1-u-1/4\).

\textbf{Zeros near one.} For \(s\ge1-\delta_0\ge4/5\), Jutila\textquotesingle s Theorem 1, (1.7), counts the zeros of all characters of the single modulus \(w\) at the \textbf{global} height \(T\). Each character has one primitive inducing character, with the same zeros in this strip. Thus \[\fitmath{\sum_{\chi\bmod w} n_\chi\ll_{\epsilon}(wT)^{(2+\epsilon)(1-s)} .}\] For the \textbf{local} count of each individual character, uniformly in the center of the ordinate interval, put \(d_0=\log D_0/L=1/4,\ a_0=1/100\). Then \[
 m_\chi\ll L^{C} X^{2(d_0+2a_0)(1-s)}.                           \tag{B.4}
\] \hyperref[s-jutila]{Jutila, Theorem 1, (1.7)} · \hyperref[s-small-summands]{Goldbach local detector}

For (B.4) use \(Z=X^{d_0+a_0}\), \(V_0=X^{d_0+2a_0}\) and the finite Möbius polynomial through \(Z\). On the line \(1-\kappa\), the Hurwitz expansion of \(L\) gives the uniform bound \[\fitmath{|L(1-\kappa+it,\chi)|\ll_\kappa q^\kappa (2+|t|)^{4.45\kappa^{3/2}}\log^{O(1)}(3+|t|).}\] Indeed Ford\textquotesingle s bound for \(\zeta(s,y)-y^{-s}\) is uniform in \(0<y\le1\), and the subtracted terms give at most \(\sum_{j\le q}j^{-1+\kappa}\). On bounded heights the Hurwitz remainder is uniformly bounded on that line. The mollifier has size \(O_\kappa(Z^\kappa)\). In the gamma-smoothed detector the displaced integral thus has exponent at most \(-a_0\kappa+(d_0+2a_0)\delta_0+4.45u\kappa^{3/2}+o(1)\). For example \(\kappa=10^{-6}\) and \(\delta_0\le10^{-9}\) make the displayed exponent less than \(-6\cdot10^{-9}+o(1)\) for \(u<0.63\). Fix these constants before taking the compact-strip margins. The factor \(q^\kappa\) is absorbed \textbf{here}, before estimating any zero counts. For \(|\Im\rho|\ge L^2\) the possible principal pole is negligible. As in the Mellin identity in Appendix A of the cited Goldbach paper, a dyadic block of length \(N\) between \(Z/2\) and \(V_0L^2\) must then have modulus \(\gg 1/L\) at each such zero. The coefficients are bounded by the divisor function. Integrating over disks of radius \(1/L\) around these zeros costs \(L^{O(1)}\) since their overlap for one character is \(O(L)\). The ordinary mean-value bound on the translated interval gives \(L^{O(1)}(D_0+N)N^{1-2s}\) per dyadic block, using \(\sum_{n\le2N}\tau(n)^2\ll N\log^3(2N)\). As \(N\gg D_0\), this proves (B.4), including the \(O(L^{O(1)})\) low zeros per character. \hyperref[s-ford]{Ford, Theorem 1}

In (B.3) sum \(n_\chi m_\chi\le n_\chi\max_{\chi'}m_{\chi'}\) over \(\chi\). With strip width \(1/L\), the exponent multiplying \(1-s\) in the squared norm is bounded above by \[\fitmath{-2+(2+\epsilon)\big(u+(\log w)/L\big)+2(d_0+2a_0)<-0.19}\] for \(\epsilon=1/100\) and sufficiently large \(X\), since \(-2+2.01(0.63)+0.54=-0.1937\). All modulus dependence here is inside an exponent multiplied by \(1-s\). By (B.1), every occupied strip has \((1-s)L\gg B_X\). The triangle inequality in the joint norm over characters and the real interval costs only powers of \(L\) over the \(O(L)\) strips. Since \(B_X/A\to\infty\), this proves (B.2).

\subsubsection*{From a class average to prime sources}\label{from-a-class-average-to-prime-sources}

Call a prime \(p\in P\) bad if the sharp weighted count in \((p,p+H]\) in its own class \(a=p\bmod w\), multiplied by \(\varphi(w)/H\), is below \(1-5/A\). For every \(x\in[p,p+w)\), the right edge moves by at most \(w\), adding at most two integers in that class, each of weight \(O(L)\). Since \(\psi\le1\) and \(m_\psi\ge1-2/A\), we get \(\varphi(w)S_a(x)/H\le m_\psi-1/A\) for large \(X\). The intervals \([p,p+w)\) are disjoint for bad primes in a given class. After summing over classes, (B.2) on the enlarged outer interval gives \[\fitmath{\#\{p\in P:\ p\text{ bad}\}
 \ll \frac{\varphi(w)}{w}A^2Y e^{-c_\eta B_X}.}\] Each bad source accounts for at least \(w/A^2\) in the sum of the squared deviations over its class. Since \(|P|\asymp Y/L\) on every block, the bad fraction is \(\ll LA^2e^{-c_\eta B_X}\). Choose \(\lambda_\eta=\min(1,c_\eta/2)\), where \(c_\eta\) is the constant in (B.2), and take \(v\to\infty\) with \(v\le\lambda_\eta U_X\). If \(B_X=A^2(1+v)\), then \(c_\eta B_X-v-A-2\log A\to\infty\). If \(B_X=U_X\), then \(c_\eta B_X-v\ge c_\eta U_X/2\) and \(U_X/A\to\infty\). Hence the bad fraction is \(o(e^{-v})\) in both cases. The primes within \(H\) of the right endpoint also make up \(o(e^{-v})\), since \(H/Y=X^{\eta-3/4+o(1)}\). This argument is the reason that a class-averaged bound suffices even though the sources themselves are primes. \hyperref[theorem-1-the-number-of-shifts-for-a-fixed-fraction]{Prime supply on the outer interval}

For every remaining prime the window lies in \(I\). Prime powers of exponent at least two contribute \(O((1+H/\sqrt X)L^2)\) there, by spacing powers separately at each exponent. This is \(o(H/(\varphi(w)A))\). Prime weights are at most \(L+O(1)\). Thus a uniform draw from \(w,2w,\ldots,\lfloor H/w\rfloor w\) has probability at least \(b_X=(1-o(1))d_w/L\) of giving this prime a different partner in \(I\). Take \(\lceil(v+\log 2)/b_X\rceil\) independent draws. Their expected missed fraction on the good sources is at most \(e^{-v}/2\). Including the discarded sources leaves expectation at most \(e^{-v}\) for large \(X\). Some list attains this bound, and deleting duplicates preserves each hit. This proves (3.2).

For the matching upper estimate on the one-draw probability at \(v=A\), replace \(\psi(t)\) by \(\psi((t+3/A)/(1+6/A))\). This is one on \([-1/A,1+1/A]\) for large \(X\) and its integral is at most \(1+6/A\). Formula (B.2) applies after a translation of the starting point and a change of \(H\) to \((1+6/A)H\), since the chosen height has a fixed exponent margin. At every \(x\in[p,p+w)\) the expanded weight majorizes the full sharp window from \(p\) to \(p+H\), since \(w/H=o(1/A)\). Thus a normalized sharp count exceeding \(1+8/A\) makes the smoothed count exceed the mean \(m_\psi\le1\) by at least \(1/A\) there when normalized by its longer window length \((1+6/A)H\), since \((1+8/A)/(1+6/A)>1+1/A\) for large \(X\). The disjoint-interval argument bounds this tail by the same exceptional fraction. With \(b\) as in Appendix A and \(v=A\), we obtain \[
 \rho_p=(1+o(1))b \quad\text{outside a fraction }o(L^{-N})
        \text{ of the prime sources for each fixed }N.                    \tag{B.5}
\] Here \(\rho_p\) is the fraction of the list \(\{w,2w,\ldots,\lfloor H/w\rfloor w\}\) that sends \(p\) to a prime in the block. The comparison scale is \(b=(W/\varphi(W))/L\) from (A.1), with \(W\) the primorial through \(L/4\). Indeed \(B_X\asymp A^3\), the endpoint costs \(O(HL/Y)\), and \(w/\varphi(w)\sim e^\gamma A\). If the current missed fraction is \(u\), some positive shift covers at least \((1-o(1))b(u-\epsilon_X)|P|\) new sources, where \(\epsilon_X=o(1/L)\) is independent of the history. Previously chosen shifts have zero new coverage. Iteration gives \(u_k\le\epsilon_X+(1-\epsilon_X)(1-(1-o(1))b)^k=e^{-e^\gamma C}+o(1)\) at \(k=\lfloor CL/A\rfloor\).

The individual pair bound from the \hyperref[lower-coefficient]{proof of the lower coefficient}, with \(\alpha=s_{3/4}=1/4\), also bounds the new gain \(d_j=u_j-u_{j+1}\) of any shift by \((8+o(1))b\), where \(u_j\) is the proportion still missed. For a list of length \(s\le k\) let \(N_\xi\) count gains at least \(b(u_j+\xi)\), with fixed \(\xi\ge0\). Telescoping \((1-b)^s-u_s=\sum_{j<s}(1-b)^{s-1-j}(d_j-bu_j)\) and bounding the other gains gives \[\fitmath{\frac{N_\xi}{k}\ge\frac{[a_C-u_s-\xi(1-a_C)]_+}{8\lambda}-o(1),
 \qquad \lambda=e^\gamma C,\quad a_C=e^{-\lambda}.}\] For example, at \(C=1\) a list missing a fraction at most \(a_C-d\) for fixed \(d>0\) needs at least \((d/(8e^\gamma)-o(1))k\) positive-surplus steps. This follows by taking \(\xi>0\) and then letting \(\xi\downarrow0\).

\protect\phantomsection\label{partner-frequencies}{}

\subsubsection*{Proof of Theorem 4}\label{proof-of-theorem-4}

Return to the notation of Theorem 4, with \(\eta=\beta\). In this proof \(b=w/(\varphi(w)L)\) uses the actual modulus for the given \(v\). An asymptotic equivalent for \(b\) alone would lose control of small probabilities.

\textbf{One source.} Write \(\rho_p=M^{-1}\#\{1\le i\le M:p+iw\in P\}\). For any fixed \(D_0>0\), after shrinking \(\lambda_{\beta,C}\) in terms of \(D_0\), all but \(o(e^{-D_0 v})\) of the source fraction satisfy \[
 \rho_p=b(1+O(1/L)). \tag{B.5a}
\]

In the proof of (B.2) take the smoothing transition \(\delta=L^{-2}\) in place of \(1/A\), using a bump supported in \((0,1)\) equal to one on \([\delta,1-\delta]\) with derivatives \(O_j(\delta^{-j})\). In the explicit formula the tail bound now uses \(L^2X/(HT)\), still \(X^{1-\eta-u+o(1)}\) for fixed \(u>1-\eta\). The remaining Jensen and zero counts use only mass, support and the same conductor. Hence (B.2) holds with \(e^{-c_\eta B_X}\) after decreasing \(c_\eta>0\) if needed, where \(B_X=\min(A^2(1+v),U_X)\). For the upper sandwich enlarge the interval by \(3\delta H\) on both ends, translate the start and use length \((1+6\delta)H\) as in the proof of (B.5). The strict height margin persists. Both sandwiches apply over \([p,p+w)\) since \(wL\varphi(w)/H=o(\delta)\).

For a given reduced class these intervals of length \(w\) are disjoint. A normalized sharp weighted deviation exceeding \(10\delta\) costs \(\gg w\delta^2\) in its integrated square. Summing over classes as in the proof of (B.5), and discarding the right boundary, removes a fraction \[\fitmath{\ll L\delta^{-2}e^{-c_\eta B_X}+HL/X^{3/4}=o(e^{-D_0 v}).}\] For the second branch of \(B_X\) choose \(\lambda_{\beta,C}<c_\eta/(2D_0)\), and for the first use \(A^2(1+v)\gg A+v\) with ratio tending to infinity. Prime powers cost \(O((1+H/\sqrt X)L^2)\) per window before normalization. This is negligible since \(w=X^{o(1)}\). Removing the prime weights, each \(L+O(1)\), and using \(Mw/H=1+O(w/H)\) proves (B.5a).

\textbf{A simultaneous hit in one draw.}

Uniformly for distinct primes \(p,p'\in P\), \[
 \rho_{pp'}=M^{-1}\#\{i\le M:p+iw,\ p'+iw\in P\}
       \ll_\eta A^2/L^2\ll_\eta b^2 . \tag{B.5b}
\] To see this, ignore the right boundary and sieve the integer \(i\) against the two distinct roots modulo each prime \(r\nmid 2w(p-p')\) through \(R=M^{1/10}\). No desired prime value is that small. For squarefree \(d\) composed of these primes the root count is \(2^{\omega(d)}\) and the density is \(g(d)=2^{\omega(d)}/d\). Put \(h(d)=\prod_{r\mid d}2/(r-2)\) and \(J=\sum_{d\le R}h(d)\) on these divisors.

For completeness, the quadratic Selberg weights supported on these \(d\) can be defined by inversion of \(\sum_{d:\,s\mid d}\lambda_d g(d)=\mu(s)h(s)/J\) for \(s\le R\). Then \(\lambda_1=1\) and \(|\lambda_d|\le 1/g(d)\le R\). The identity \(g([d,e])=g(d)g(e)\sum_{s\mid(d,e)}1/h(s)\) gives quadratic main term \(M/J\). The rounding error is \(O(R^6)\), using at most \(R^2\) pairs, \(R^2\) for the coefficient product and \([d,e]\le R^2\) for the number of roots. The square is one on sifted integers and nonnegative elsewhere.

Restrict the Euler product for \(J\) to primes \(\le R^{1/8}\) before imposing \(d\le R\). In the associated probability measure the expected \(\log d\) is at most \(\sum_{r\le R^{1/8}}2\log r/r=(1/4+o(1))\log R\). Thus at least half the product mass satisfies \(d\le R\). The full product over odd primes through \(R^{1/8}\) is \(\asymp(\log R)^2\). Omitting the divisors of \(2w|p-p'|=X^{O(1)}\) costs \(O(A^2)\), by Mertens through \(L\) and \(O(L/\log L)\) larger prime divisors, each contributing \(1+O(1/L)\). Since \(\log R\asymp_\eta L\) and \(w/\varphi(w)\asymp A\), this proves (B.5b). No lower bound on any prime pair is used.

\textbf{Concentration across the block.}

First draw \(K\) indices independently with replacement. Their probability of repetition is at most \(K^2/(2M)=o(1)\). Conditioning on no repetition gives the claimed subset model. For a good source the exact binomial mass \(P_{p,j}\) satisfies, uniformly in \(j\le Cv\), \[\fitmath{P_{p,j}=\binom Kj\rho_p^j(1-\rho_p)^{K-j}
       =\pi_j(v)\exp(O_C(vb+v/L+b)) .}\] Indeed \(K\rho_p=v+O(v/L+b)\), \(j^2/K=O_C(vb)\), and \(K\rho_p^2=O(vb)\). Thus the means on good sources have relative error \(o(1)\).

For two distinct good sources set \(r=\rho_p\), \(s=\rho_{p'}\), \(t=\rho_{pp'}\), \(d=1-r-s+t\). The exact probability of \(j\) hits apiece with \(\ell\) shared draw indices is \[\fitmath{P_\ell=\frac{K!}{\ell!(j-\ell)!^2(K-2j+\ell)!}
 t^\ell(r-t)^{j-\ell}(s-t)^{j-\ell}d^{K-2j+\ell}.}\] For large \(X\), \(K>2j\) and \(r-t,s-t\gg b\). The ratio \(P_0/(P_{p,j}P_{p',j})\) equals \[\fitmath{\frac{(K-j)!^2}{K!(K-2j)!}
 (1-t/r)^j(1-t/s)^j
 \left(\frac d{(1-r)(1-s)}\right)^{K-2j}((1-r)(1-s))^{-j}
 =1+O_C(vb).}\] This follows from \(t=O(b^2)\), \(j^2/K+jb+Kb^2=O_C(vb)\). Also \[\fitmath{P_\ell/P_0\le \frac{1}{\ell!}
 \left(\frac{j^2}{K-2j+1}\frac{td}{(r-t)(s-t)}\right)^\ell
 \le \frac{(O_C(vb))^\ell}{\ell!}.}\] Consequently the joint mass differs from the product of the exact marginals by a relative \(O_C(vb)\), even for \(j=0\).

Let \(Z_j\) count good sources with \(j\) hits. The relative variance is \[\fitmath{\frac{\operatorname{Var} Z_j}{(\mathbf E Z_j)^2}
 \ll_C vb+\frac1{|P|\pi_j(v)}.}\] Using \(j!\le j^j\) for \(j\ge1\) and treating \(j=0\) directly, \(\pi_j(v)\ge\exp(-(1+C\log C)v)\) in this range. Choose \(D_0>1+C\log C\) in (B.5a). The bad sources are negligible even if they all contribute to the same cell. The sum of relative variances over \(0\le j\le Cv\) tends to zero, since \(v^2 b\ll U_X^2 A/L=o(1)\) and \(|P|\asymp X^{3/4}/L\). Chebyshev and the union bound prove (3.3).

\textbf{Corollary. Many partners at the same radius.}

Fix \(\alpha>0\) and let \(u>\alpha\) be the unique solution of \[\fitmath{u-\alpha+\alpha\log(\alpha/u)=1 .}\] The left side increases from zero to infinity there. For \(v\to\infty\) below a sufficiently small fixed multiple of \(U_X\), use (3.3) with parameter \(uv\) and \(C=1\), recomputing \(w\) at \(uv\). With probability tending to one, fewer than an \(e^{-v}\) fraction of sources have fewer than \(\lceil\alpha v\rceil\) distinct partners. Indeed the Poisson masses below this threshold sum to \(O_\alpha(v^{-1/2}e^{-v})\) by Stirling and the backward ratio \(\le\alpha/u<1\). The common list has size \[\fitmath{(e^{-\gamma}+o(1))\,\frac{u v L}{\log(L/v)} .}\] For \(\alpha=1\), \(u=3.14619\ldots\). At \(v=\log L\) this supplies \(\lceil\log L\rceil\) partners except on a fraction below \(1/L\), with \((3.14619\ldots e^{-\gamma}+o(1))L\) shifts of radius \(X^{0.3701}\). This constant describes the threshold for this random construction at leading order. For a fixed multiplier strictly between \(\alpha\) and \(u\), the single mass at \(\lceil\alpha v\rceil-1\) already exceeds \(e^{-v}\) with probability tending to one. No optimality over all lists is implied.

\subsubsection*{A power saving in the missed fraction at the longer radius}\label{a-power-saving-in-the-missed-fraction-at-the-longer-radius}

On the same three-quarter block take the unconditional radius \(R=X^{17/30+o(1)}\) from the complete-cover construction. For each fixed \(0<r<3/4\) a list of size at most \[\fitmath{\big(e^{-\gamma}\max\{r,\,2(r-11/60)\}+o(1)\big)\frac{L^2}{A}}\] misses at most \(X^{-r}|P|\) sources. Use the one-sided progression counts from that construction and put \(b_X=(1-o(1))e^\gamma A/L\). After \(k\) signed draws the expected missed fraction is at most \(e^{-kb_X}+C_0(R+1)L e^{-kb_X/2}/Y\) for an absolute \(C_0\). The first term bounds the interior contribution and the second covers both endpoint strips. Choose \(k\) large enough that each term is at most \(X^{-r}/2\). Since \(\log(Y/R)/L\to 11/60\), rounding \(k\) preserves the displayed coefficient. For \(r<11/60\) the right strip alone is \(o(X^{-r}|P|)\) and positive draws suffice. For instance \(r=1/10\) costs at most \((e^{-\gamma}/10+o(1))L^2/A\) positive shifts. \hyperref[complete-coverage-on-the-dyadic-block]{One-sided progression counts}

\subsubsection*{What the first three overlap counts determine}\label{what-the-first-three-overlap-counts-determine}

Here take \(\eta=0.3701\) and \(D=H=\lfloor X^\eta\rfloor\). Use the primorial \(W\) and the quantities \(J\), \(a_j\) and \(b\) from (A.1) and let \(r_J(p)\) count the in-block partners of \(p\) given by the list. Write \(T_j=\mathbb E_{p\in P}\binom{r_J(p)}j\), \(\Delta_j=T_j-a_j\), and \(\mathcal D=\Delta_1-5\Delta_2/6+\Delta_3/2\). In a uniformly sampled reduced class \(x\bmod W\) let \(R\) have the binomial distribution with parameters \(m_J(x),b\). Then \[\fitmath{Q(r)=1-r+\tfrac56\binom r2-\tfrac12\binom r3
     =(1-r)(r-3)(r-4)/12\le\mathbf1_{\{r=0\}},\qquad
 \mathcal D=\mathbb E Q(R)-\mathbb E_{p\in P}Q(r_J(p)).}\] Put \(f(x)=1-x+5x^2/12-x^3/12\) and \(\lambda=e^\gamma C\). The conditional expectation of \(Q(R)\) is \(f(bm_J(x))+O_C(b)\), uniformly. For \(v=kb\) and \(0\le x\le v\) the identity \[\fitmath{f(x)-f(v)=(v-x)\left(\kappa(v)+\frac{(x-(5-v)/2)^2}{12}\right),
 \qquad \kappa(v)=\frac{23-10v+3v^2}{48}>0}\] therefore gives, with \(u_J\) the missed fraction, \[\fitmath{u_J+\mathcal D\ \ge\ f(\lambda)+\kappa(\lambda)(\lambda-a_1)-o_C(1).}\] Here \(\mathbb E_x^*[bm_J(x)]=a_1\) and \(v\to\lambda\). At \(C=1\) the constant term is \(0.06985617\ldots\) and the coefficient is \(0.30637359\ldots\). A further gain is available when \(2a_1+kb\le5\). The difference between \(f(x)\) and its tangent at \(m=a_1\) is \((x-m)^2(5-2m-x)/12\), so averaging gives \(u_J+\mathcal D\ge f(a_1)-o(1)\). If \(3\nmid h\) for every entry, each entry retains at most half the reduced classes and \(a_1\le kb/2\). Since \(f\) decreases, at \(C=1\) this gives \(u_J+\mathcal D\ge f(e^\gamma/2)-o(1)=0.38104960\ldots-o(1)\). These inequalities constrain the signed discrepancy and the missed fraction jointly.

\textbf{A test for every list.} For each fixed \(j\le3\) let \(\kappa_j=8^j j!\). Given \(R_0<1/8\), choose a smooth symmetric probability density \(f\) supported inside the positive simplex \(\sum t_i<R_0\). By smoothing the uniform density from the interior one can take \(\int f^2\) arbitrarily close to \(j!/R_0^j\), the reciprocal of its volume. Its cumulative integral \(F\) has \(F(0)=1\). If every partner in a \(j\)-subset \(S\) is prime then \(D_F(n;S)=1\), so its square majorizes the joint hit. Apply (A.4) with \(2R_0<\sigma<1/4\). The \(j\) pairs of coordinates give the coefficient \(\int f^2\). Writing \(q_X(S)\) for the fraction of in-block prime sources with all those partners in the block, this gives, for every fixed \(\epsilon>0\), \[\fitmath{q_X(S)\le (\kappa_j+\epsilon)b^j c(S)+o_\epsilon(b^j),\qquad
 c(S)=\mathbb P_x^*((x+h,W)=1\ \forall h\in S).}\] Here \(R_0\) is first chosen sufficiently close to \(1/8\), then \(f\) is fixed. The individual form of (A.3) and \(\log p/L=1+o(1)\) give the stated normalization and uniformity. Summing, using \(a_j=O_C(1)\), and then letting \(\epsilon\downarrow0\) yields \(0\le T_j\le\kappa_j a_j+o_C(1)\) uniformly. Thus, with \(\mathcal D=\Delta_1-5\Delta_2/6+\Delta_3/2\), \[
 \mathcal D\le7a_1+\tfrac56 a_2+\tfrac{3071}{2}a_3+o(1).              \tag{B.6}
\] By (A.2), \(a_j\le (kb)^{j-1}a_1/j!\). Thus at \(C=1\) the coefficient of \(a_1\) in the resulting upper bound for \(\mathcal D\) tends to \(7+5e^\gamma/12+3071e^{2\gamma}/12=819.5658\ldots\). Every list with \(a_1\le1/11733\) consequently satisfies \(\mathcal D<0.069856\) for all sufficiently large \(X\). The first-moment bound alone gives \(u_J\ge1-8a_1-o(1)\). If \(a_1=o(1)\) then all three \(\Delta_j=o(1)\). Taking \(k\) distinct multiples of \(W\) below \(D\) gives \(a_1=kb\to e^\gamma\).

The cubic can also be bounded for most lists in the modified-primorial pool, where \(a_1\) is large. Fix \(C=1\), take the pool \(\mathcal B=\{w,2w,\ldots,\lfloor D/w\rfloor w\}\) constructed above at \(v=A\), and sample \(k\) distinct entries uniformly. This is a probability statement over lists on \textbf{each} prescribed block. For these lists, \(\Delta_j\to0\) in probability for \(j=1,2,3\). In particular the inequality \(\mathcal D<0.069856\) holds with probability tending to one in this sampling scheme.

Indeed \(|\mathcal B|=X^{0.3701-o(1)}\). The primes retained in \(w\) are those up to \(y\sim L/(A^2(1+A))\), apart from at most one omitted prime tending to infinity along omissions. For any fixed \(j\) shifts in the pool, the probability that a reduced \(x\bmod W\) loses some shift to a prime dividing \(W\) is at most \(j\sum_{\ell\mid W,\ \ell\nmid w}1/(\ell-1)=o(1)\). This follows from Mertens\textquotesingle{} estimate and \(\log y/\log z\to1\). Thus \(a_j=(1+o(1))b^j\binom{k}{j}\to\lambda^j/j!\), uniformly for these lists.

For a prime \(p\in P\), let \(\rho_p\) be the fraction of the pool that gives \(p\) an in-block partner. Equation (B.5) gives \(\rho_p=(1+o(1))b\) outside a fraction \(o(L^{-N})\) of sources for every fixed \(N\). Specifically the two tails at \(v=A\) cost \(O(LA^2e^{-cB_X})\) with \(B_X\asymp A^3\), and the endpoint costs \(O(DL/Y)\). For \(j\) draws without replacement the probability all hit \(p\) is \(\rho_p^j+O_j(1/|\mathcal B|)\), by coupling with draws with replacement. Averaging over \(p\) gives \(\mathbb E_J T_j\to\lambda^j/j!\).

For concentration, the bound above gives \(q_X(S)\le(\kappa_j+1)b^j\) for all sufficiently large \(X\). Replacing one sampled shift changes \(T_j\) by at most \((\kappa_j+1)b^j\binom{k-1}{j-1}=O_j(b)\), since the added and removed contributions both belong to the interval from zero to this upper bound. In sequential sampling without replacement, completions after two different next choices can be coupled by transposing those choices. Their final sets differ by at most one replacement. The exposure martingale therefore gives \(\operatorname{Var}_J T_j=O_j(kb^2)=o(1)\). This proves convergence in probability for each of the three counts.

\textbf{A uniform bound after adaptive replacements.} On every prescribed block there is a \(k\)-element list in this pool with \(|\mathcal D|=o(1)\), by the preceding convergence. Starting from such a list, an adversary may inspect all primes and replace up to \(\lfloor k/70000\rfloor\) entries by arbitrary allowed signed shifts. Every resulting list satisfies \(\mathcal D_{\rm new}<0.069856\) for large \(X\). Indeed one replacement also changes \(a_j\) by at most \(b^j\binom{k-1}{j-1}\). With \((w_1,w_2,w_3)=(1,5/6,1/2)\) and \(kb\le9/5\), the total possible change satisfies \[\fitmath{|\mathcal D_{\rm new}-\mathcal D_{\rm old}|
 \le\frac{1}{70000}\sum_{j=1}^3
          \frac{w_j(\kappa_j+2)(9/5)^j}{(j-1)!}
 =\frac{1212723}{17500000}<0.06930 .}\] This class allows a fixed positive fraction of choices to depend arbitrarily on the block. The argument presupposes proximity to a list with small initial discrepancy.

For general lists the unconditional upper bound \(\mathcal D<0.069856\) at \(C=1\) remains open. The cubic gives negative weight to sources with two partners or at least five partners, so a positive missed fraction alone does not determine its sign.

\protect\phantomsection\label{five-overlap-moments}{}

\subsubsection*{Sharp tests using five overlap counts}\label{sharp-tests-using-five-overlap-counts}

If \(Q(r)=\sum_{j=0}^5 c_j\binom rj\le\mathbf1_{\{r=0\}}\) on nonnegative integers, set \(G(x)=\sum_{j=0}^5c_jx^j/j!\). Conditional on a reduced class, \(\mathbb E Q(R)=G(bm_J(x))+O_C(b)\). Thus, whenever \(G\) decreases on \([0,kb]\), \(u_J-\sum_{j=1}^5c_j\Delta_j\ge G(\lambda)-o_C(1)\). The following two choices give sharp bounds at \(C=1\), where \(kb<2\) eventually. \[\fitmath{\begin{array}{c|c|c}
\text{roots of }Q & (c_0,c_1,c_2,c_3,c_4,c_5) & G(e^\gamma)\\ \hline
1,2,3,5,6 & (1,-1,1,-1,14/15,-2/3) & 0.15514471\ldots\\
1,3,4,8,9 & (1,-1,65/72,-17/24,5/12,-5/36) & 0.13778410\ldots
\end{array}}\] In each case \(Q(0)=1\). The root at one and two pairs of consecutive integer roots give \(Q(r)\le0\) at every positive integer. Taking finite differences gives the displayed coefficients. For the two rows the degree-four Bernstein coefficients of \(-G'\) on \([0,2]\) are respectively \((1,1/2,1/3,17/90,1/5)\) and \((1,79/144,1/3,31/144,4/27)\), all positive. For the first row the coefficients of \(-G'(2+t)\) in increasing powers of \(t\) are \((1/5,1/45,7/30,1/15,1/36)\), so its inequality also holds for every fixed \(C>0\).

The first row gives the largest possible lower bound on the mass at zero from the five exact moments \(\mathbb E\binom rj=\lambda^j/j!\) at \(\lambda=e^\gamma\). To see attainment, solve these five equations and the mass-one equation on the support \((0,1,2,3,5,6)\). The masses, within \(10^{-6}\) of the values shown, are \((0.155145,0.372455,0.110800,0.321408,0.018359,0.021833)\). They are all positive and \(Q=\mathbf1_{\{0\}}\) on their support. Every other minorant of degree at most five has the same expectation under these moments as under this distribution, hence expectation at most its mass at zero.

For the second row write \(E_5=\max_{1\le j\le5}(-1)^{j+1}\Delta_j\). Since \(\sum_{j=1}^5|c_j|=19/6\), one obtains \[\fitmath{u_J+\tfrac{19}{6}E_5\ \ge\ 0.13778410\ldots-o(1).}\] In particular \(u_J=o(1)\) would require \(E_5\ge0.043510769\ldots-o(1)\). This threshold is exact for the moment problem with comparison moments \(\lambda^j/j!\). Impose zero mass at zero and solve \[\fitmath{\sum_{r\in S}p_r=1,\qquad
 \sum_{r\in S}\binom rj p_r=\lambda^j/j!+(-1)^{j+1}\epsilon,\quad
 1\le j\le5,\qquad S=\{1,3,4,8,9\}.}\] In increasing order the masses are within \(10^{-6}\) of \((0.681541,0.139123,0.177595,0.000380,0.001362)\). The second polynomial vanishes on \(S\), giving \(\epsilon=6G(\lambda)/19\). This establishes sharpness over probability distributions with these five moment constraints. For reproducibility, both linear systems have the displayed binomial matrices, and their right sides are polynomials in \(\lambda\). Rational elimination and substitution of \(1.78107241798<e^\gamma<1.78107241801\) certify the stated intervals. The latter enclosure follows by the alternating Euler--Maclaurin bound for \(H_{256}-\log256-\gamma\) through \(1/(120\cdot256^4)\) and the Taylor series of the exponential.

\protect\phantomsection\label{conditional-radius-profile}{}

\subsubsection*{The conditional optimum as a function of the shift radius}\label{the-conditional-optimum-as-a-function-of-the-shift-radius}

Keep \(Y=X^{3/4}\). Assume for every fixed \(j\ge1\) that admissible \(E=\{0,h_1,\ldots,h_j\}\) with distinct offsets \(|h_i|\le D=o(X)\) have \((1+o_j(1))Y\mathfrak S(E)/L^{j+1}\) prime translates with source in \(I\), uniformly over the offsets on the prescribed block. Inadmissible tuples give zero for large \(X\) since all targets are \(\asymp X\). Let \(u_*(D,k)\) be the smallest missed fraction with at most \(k\) distinct nonzero signed shifts. For either external or in-block targets, if \(L^2\le D=o(X)\) and \(k\log\log D/L=O(1)\), then \[\fitmath{u_*(D,k)=\exp\!\left(-e^\gamma k\,\frac{\log\log D}{L}\right)+o(1).}\]

For external targets set \(z=(\log D)/4\) and use (A.1) with this primorial. Its singular-series tail is \(1+O_j(1/\log z)\) by the discriminant estimate in (A.3). Thus \(T_j^{\rm ext}=a_j+o(1)\), uniformly in the list, since \(kb=O(1)\). Upper and lower Bonferroni sums squeeze the external missed fraction to \(\mathbb E_x^*(1-b)^{m_J(x)}+o(1)\). At fixed order \(m\) their limiting width is at most \((\limsup_{X\to\infty}kb)^{m+1}/(m+1)!\), which tends to zero as \(m\to\infty\). This gives the lower bound \((1-b)^k-o(1)\) for either convention. When \(D=X^\beta\) for fixed \(0<\beta<3/4\), the in-block moments also satisfy \(T_j=a_j+o(1)\) uniformly since clipping costs at most \(O_j(k^j(D+1)/|P|)=o(1)\) at each fixed order. \hyperref[s-gallagher-poisson]{Gallagher\textquotesingle s factorial-moment argument}

For attainment put \(R=\min(D,X^{3/8})\), \(z'=(\log R)/4\), and \(W'=\prod_{\ell\le z'}\ell\). The shifts \(W',2W',\ldots,kW'\) fit below \(R\) since \(R\ge L^2\), \(W'=R^{1/4+o(1)}\) and \(k=O(L)\). Each fixed \(j\)-subset preserves all reduced classes through \(z'\) and loses proportion at most \(j\sum_{z'<\ell\le z}1/(\ell-1)=o(1)\) above \(z'\), since \(z'\asymp z\). Summing over the subsets gives comparison moment \(\binom{k}{j}b^j+o(1)\). The same squeeze yields \((1-b)^k+o(1)\). Clipping these positive partners to \(I\) affects at most \(R+1=o(|P|)\) sources. Finally \(b\sim e^\gamma\log\log D/L\).

In particular, at the original budget \(k=\lfloor CL/\log L\rfloor\) the conditional optimum for every \(1\le D=o(X)\) is \[\fitmath{u_*(D,k)=\exp\!\left(-e^\gamma C\,\frac{\log(1+\log D)}{\log L}\right)+o(1).}\] For \(D\le L^2\) the single-shift sieve already gives the formula unconditionally. The individual singular series for even shifts are \(O(1+\log\log(3L^2))\), by truncation at \(2\log L\) and the discriminant tail above. The union of at most \(k\) shifts consequently covers at most a fraction \(O_C(\log\log L/\log L)=o(1)\). At \(D=\exp(L^\xi)\), \(0<\xi<1\), the limit is \(\exp(-e^\gamma C\xi)\). At every fixed power radius \(D=X^\beta\), \(0<\beta<1\), it is \(\exp(-e^\gamma C)\), including the full block radius \(D=Y\). At the radius-adjusted budget \(\lfloor CL/\log\log(D/L)\rfloor\) the same limit \(\exp(-e^\gamma C)\) holds under the tuple hypothesis for \(L^2\le D=o(X)\), since \(\log\log D=\log\log(D/L)+O(1)\) there.

\textbf{Acknowledgement.} OpenAI tools assisted with the mathematical arguments, literature search and preparation of this manuscript.

\protect\phantomsection\label{distinct-assignment}{}

\section*{Appendix C. Distinct shifts for the representations of an even integer}\label{appendix-c-distinct-shifts-for-the-representations-of-an-even-integer}

The estimates (B.5a) and (B.5b) also allow several prescribed primes to be assigned different shifts from the same list. We apply them to the large summands of each even integer in the block. A shift may be reused for a different even integer.

\textbf{Proposition C.1.} Let \(L=\log X\), \(A=\log L\), \(Y=X^{3/4}\), \(I=(X,X+Y]\), \(I_e=I\cap2\mathbb Z\) and \(H_0=\lfloor L^2\rfloor\). Write \(K_0\) for the number of odd primes through \(H_0\), \(\mu=K_0/L\sim L/(2A)\), and \(r_N\) for the number of representations of \(N\) as in the set on the left below. For a set of positive even shifts \(\mathcal J\), call \(N\) matched if there is an injection \[\fitmath{\{(p,q):p+q=N,\ 3\le p\le H_0,\ p,q\text{ prime}\}\longrightarrow\mathcal J}\] such that the shift \(d\) assigned to \((p,q)\) satisfies \(q+d\) prime and \(N+d\in I\). Thus the small summand stays fixed and each representation moves to a different total. The injection can depend on \(N\). Empty families count as matched.

Fix \(0.37<\eta<3/4\), for example \(\eta=0.3701\). Use the modified primorial \(w\) in Appendix B with parameter \(v=A\). Put \[\fitmath{b=\frac{w}{\varphi(w)L}\sim e^\gamma A/L,\qquad
 M=\lfloor X^\eta/w\rfloor.}\] For \(0\le K\le M\), choose one uniform \(K\)-element subset \(\mathcal J\) of \(\{w,2w,\ldots,Mw\}\) for the whole block. Write \(Z_K\) for the fraction of matched even integers in \(I_e\). For each fixed real \(t\) and \(K=\lfloor(\log\mu+t)/b\rfloor\), \[
 Z_K=\frac1{|I_e|}\sum_{N\in I_e}
           \exp\!\left(-e^{-t}\frac{r_N}{\mu}\right)+o_{\mathbb P}(1).
 \tag{C.1}
\] The right side retains the actual representation counts. No limiting distribution for \(r_N/\mu\) is assumed. In particular when \(r_N/\mu\to z>0\) for a sequence of good endpoints as defined below, its matching probability tends to \(\exp(-z e^{-t})\).

\begin{itemize}
\tightlist
\item
  If \(Kb-\log\mu\to+\infty\), then \(Z_K\to1\) in probability. In particular \(K=\lceil A/b\rceil=(e^{-\gamma}+o(1))L\) suffices. A single list therefore works on all but \(o(Y)\) even integers, simultaneously for every smaller cutoff by restriction.
\item
  If \(\omega=\log\mu-Kb\to\infty\), with probability tending to one all but \(o(Y)\) endpoints satisfying \(r_N>\mu e^{-\omega/2}\) fail to match. The number of endpoints covered by this assertion depends on the distribution of \(r_N\).
\end{itemize}

A match at an empty endpoint supplies no representation. The proposition estimates the cost of moving existing representations. It asserts no lower bound on the optimal size of an adaptive list.

\subsubsection*{Good endpoints}\label{good-endpoints}

Discard endpoints within \(H_0+X^\eta\) of either boundary. For the rest, every \(q=N-p\) lies in \(I\) and every shift in the pool keeps \(N+d\) in \(I\). By (B.5a) and (B.5b) with \(v=A\), outside a fraction \(o(L^{-D})\) of source primes for any fixed \(D\), \[\fitmath{\rho_q=\Pr_d(q+d\text{ prime})=b(1+O(1/L)).}\] For any two distinct sources \(\rho_{qq'}\ll_\eta b^2\) uniformly. Here \(d\) is a single uniform draw. A bad prime affects at most \(K_0\le H_0\) endpoints, so \(o(Y)\) further endpoints are lost. Call the rest good. This use of (B.5a) requires the sharpened smoothing tolerance there since a relative \(O(1/A)\) error would move the transition by constant order in \(t\).

First work with independent draws. The probability of a repeat at \(K=O(L)\) is \(O(K^2/M)=o(1)\), so all conclusions transfer to sampling without replacement. Make a bipartite graph at each good endpoint, with its \(r_N\) large primes on the left and the draw indices on the right. A prime is adjacent to a draw when it is sent to a prime.

\subsubsection*{Isolated vertices}\label{isolated-vertices}

Fix \(D>0\) and consider any set of \(r\le D\mu\) distinct good sources. The probability in one draw of hitting at least one of any fixed \(\ell\) of them is \(\ell b+O_\ell(b/L+b^2)\) by the first two inclusion-exclusion bounds. Hence at \(Kb=\log\mu+t+O(b)\), the number \(Z\) of isolated sources satisfies \[\fitmath{\mathbf E (Z)_\ell=(r)_\ell\mu^{-\ell}e^{-\ell t}(1+o(1)),}\] with falling factorials, uniformly for \(r\le D\mu\). Indeed \(K(b/L+b^2)=o(1)\). The Bonferroni bounds for \(\Pr(Z=0)\) at consecutive fixed orders and the exponential power series on the bounded interval \([0,De^{-t}]\) now give \[
 \Pr(Z=0)=\exp(-e^{-t}r/\mu)+o(1).                               \tag{C.2}
\]

\subsubsection*{Other failures of Hall\textquotesingle s condition are negligible}\label{other-failures-of-halls-condition-are-negligible}

Suppose no source is isolated, but there is no matching covering the left side. An inclusion-minimal deficient set of \(s\ge2\) sources has exactly \(s-1\) neighbors. Indeed removing any source must leave at least \(s-1\) neighbors. Thus each of those neighbors touches at least two members of the set. This is the only property of the graph used below besides Hall\textquotesingle s marriage theorem.

Let \(u_s\) be the minimum, over sets of \(s\) of these sources, of the one-draw probability of touching the set. The pair bound and the first two moments of the hit count in one draw give, uniformly for \(s\le D\mu\), \[\fitmath{u_s\ge sb(1-O(1/L)-O(sb)),\qquad u_s\ge c_D sb ,}\] for some \(c_D>0\). Indeed if \(V\) counts sources hit in the set, then \(\mathbb E V=sb(1+O(1/L))\) and \(\mathbb E[V(V-1)]\ll s^2b^2\). Use \(\Pr(V>0)\ge\mathbb E V-\tfrac12\mathbb E[V(V-1)]\) and \(\Pr(V>0)\ge(\mathbb E V)^2/\mathbb E[V^2]\), noting \(\mu b=O(1)\). A draw touches at least two members with probability at most \(C s^2 b^2\) by the pair bound. Taking a union bound over the deficient set and its neighborhood and using independence across draws bounds the probability at size \(s\) by \[
 \binom rs\binom K{s-1}(C s^2 b^2)^{s-1}
       \exp(-(K-s+1)u_s).                                         \tag{C.3}
\] The product before it is at most \[\fitmath{(er/s)^s(C' K s b^2)^{s-1}\le C_D\mu(C_D\log\mu)^{s-1},}\] as \(r\le D\mu\) and \(Kb^2=O(\log\mu/\mu)\). Choose a small fixed \(\delta>0\). For \(sb\le\delta\), \((K-s+1)u_s\ge(3/4)s\log\mu\) for large \(X\) by the first bound. Summing from \(s=2\) is \(O_D(\log\mu/\sqrt\mu)\). For \(sb>\delta\) one has \(s\gg\mu\) and \((K-s+1)u_s\ge(c_D/2)s\log\mu\) by the second bound. Its sum tends to zero as well. Therefore (C.2) is also the full matching probability, uniformly for \(r\le D\mu\).

\subsubsection*{One common list and both sides of the transition}\label{one-common-list-and-both-sides-of-the-transition}

For good endpoints \(N,N'\) at distance greater than \(H_0\), the source sets are disjoint. If \(r_N,r_{N'}\le D\mu\), applying (C.2) to their union and the Hall error to each separately gives covariance \(o(1)\) for the two matching indicators. This argument allows shifts to be reused at different endpoints. The fraction of nearby pairs is \(O(H_0/Y)=o(1)\). Hence the block average restricted to these endpoints concentrates about its mean. The first moment over even \(N\) is \((2+o(1))\mu\). Indeed, each of the \(K_0\) choices of \(p\) leaves \((1+o(1))Y/L\) prime choices in \(I-p\), by the prime number theorem on \(I\) and an endpoint error \(O(H_0)\). Thus the omitted high counts have fraction \(O(1/D)\). First take the large-\(X\) limit, then \(D\to\infty\). This proves (C.1).

For the upper side, \(A-\log\mu=\log(2A)+o(1)\to\infty\). Couple subsets by taking prefixes of a random permutation of the pool. Equation (C.1) at any fixed positive \(t\) gives a missed fraction at most \((2+o(1))e^{-t}+o_{\mathbb P}(1)\) by \(1-e^{-x}\le x\). Monotonicity and then \(t\to\infty\) give the claim.

For the lower side write \(\omega=\log\mu-Kb\to\infty\). A good endpoint with \(r_N>\mu e^{-\omega/2}\) has expected isolated count \((1+o(1))r_Ne^{-Kb}\ge(1+o(1))e^{\omega/2}\). The two-source estimate gives joint isolation probability \((1+o(1))e^{-2Kb}\) uniformly, since \(K(b/L+b^2)=o(1)\). The relative variance consequently tends to zero. The probability of matching any such endpoint is uniformly \(o(1)\), so by Markov\textquotesingle s inequality only \(o(Y)\) of them match with high probability.

\protect\phantomsection\label{sampling-a-representation}{}

\subsubsection*{Sampling a representation}\label{sampling-a-representation}

\textbf{Corollary C.2.} Given the list in Proposition C.1, sample one of the \(\sum_{N\in I_e}r_N\) representations uniformly. Write \(m_N\) for the indicator that the entire family at \(N\) admits the injection in C.1. The probability that the sampled representation belongs to such a family is \[\fitmath{R_K=\frac{\sum_{N\in I_e}r_N m_N}{\sum_{N\in I_e}r_N}.}\] A family admitting only a partial matching contributes zero to the numerator. Empty families carry no weight.

Put \(g_N=r_N/\mu\) and write \(\mathbb E_e\) for the uniform average on \(I_e\). For fixed \(t\in\mathbb R\), \(x=e^{-t}\) and \(K=\lfloor(\log\mu+t)/b\rfloor\), \[
 R_K=\frac{\mathbb E_e[g_N\exp(-xg_N)]}{\mathbb E_e g_N}
        +o_{\mathbb P}(1),\qquad
 Z_K-R_K\ge\frac{e^{-3x/2}-e^{-2x}}{6}+o_{\mathbb P}(1).
 \tag{C.4}
\] For any sequence of list sizes \(0\le K=K(X)\le M\), \[
 R_K\xrightarrow{\mathbb P}
 \begin{cases}
 0 & \text{if } Kb-\log\mu\to-\infty,\\
 1 & \text{if } Kb-\log\mu\to+\infty .
 \end{cases}                                                   \tag{C.5}
\] At \(K=\lfloor(\log\mu)/b\rfloor\) we have \(R_K\le 1/(2e)+o_{\mathbb P}(1)\). At \(K=\lceil A/b\rceil\) the same random list gives \(R_K,Z_K\to1\) jointly in probability. Both list sizes are asymptotic to \(e^{-\gamma}L\), since \(\log\mu=A-\log(2A)+o(1)\). The distinction between them is lost if one keeps only the leading term.

\textbf{Controlling large families.} Proposition C.1 gives \(\mathbb E_e g_N=2+o(1)\). We need \(\mathbb E_e g_N^2\ll1\) to control the weight of the omitted totals. Two different representations of the same total have the form \((p+h,q)\) and \((p,q+h)\) in some order, with \(0<h\le H_0\) even. Thus the small and large prime pairs have the same difference.

For an interval of length \(U\) the number of prime pairs \(n,n+h\) with \(n\) in the interval is \(\ll F(h)^2U/(\log U)^2\), with \(F(h)=\prod_{\ell\mid h,\ \ell>2}(\ell-1)/(\ell-2)\) over primes. Indeed apply the \hyperref[partner-frequencies]{two-root sieve of (B.5b)} to \(n,n+h\) with \(R=U^{1/10}\), setting aside \(O(R)\) pairs with an entry at most \(R\). Omitting odd primes dividing \(h\) costs at most \(\prod_{\ell\mid h,\ \ell>2}\ell/(\ell-2)\le F(h)^2\) in the Euler product, and the rounding error is \(O(R^6)\). Apply this bound to \(p\) in \((0,H_0]\) and \(q\) in \((X-H_0,X+Y]\). Dropping the restriction \(p+h+q\in I_e\) gives \[
 \sum_{N\in I_e}r_N(r_N-1)
 \ll \frac{YH_0}{L^2(\log H_0)^2}\sum_{h\le H_0} F(h)^4
 \ll Y\mu^2.                                                    \tag{C.6}
\] The last step uses the \hyperref[proof-of-theorem-5]{divisor expansion in the proof of Theorem 1} at \(v=4\) and \(K_0\sim H_0/\log H_0\). Adding the diagonal proves the second-moment bound.

\textbf{One list under the new sampling rule.} Restrict first to good totals with \(g_N\le D\) for fixed \(D\). In the proof of (C.1), multiplying \(m_N\) by \(g_N\) multiplies the uniform error in its mean by at most \(D\). For two such totals farther than \(H_0\) apart the covariance is still \(o(1)\), by (C.2) on the union of at most \(2D\mu\) sources and the Hall estimate for each family. Nearby pairs contribute \(O(D^2H_0/Y)\) to the variance. Hence on this restricted set we may replace \(m_N\) by \(\exp(-xg_N)\) in the weighted block average with error \(o_{\mathbb P}(1)\). The discarded totals with \(g_N>D\) cost at most \(\mathbb E_e[g_N^2]/D\) in either average. The bad totals cost \(o(1)\) by Cauchy--Schwarz and (C.6). Let \(X\to\infty\) first and then \(D\to\infty\), and divide by \(\mathbb E_e g_N\). This proves the formula for \(R_K\).

Under sampling by representation the mean of \(g_N\) is \(\nu_X=\mathbb E_e[g_N^2]/\mathbb E_e g_N=O(1)\). Jensen\textquotesingle s inequality and \(\sup_{z\ge0}z e^{-xz}=1/(ex)\) give \[\fitmath{e^{-x\nu_X}\le
 \frac{\mathbb E_e[g_N\exp(-xg_N)]}{\mathbb E_e g_N}
 \le\min\left\{1,\frac{1}{ex\,\mathbb E_e g_N}\right\}.}\] At \(t=0\) this gives the stated upper bound. Couple all lists by prefixes of one uniform permutation as in C.1. Each \(m_N\) increases weakly with \(K\). Compare first with the list for any fixed \(t\), then let \(t\to-\infty\) in the upper bound or \(t\to+\infty\) in the lower bound. This gives (C.5). At \(\lceil A/b\rceil\) the two conclusions hold together by the union bound.

\textbf{Why the two fractions differ.} Totals divisible by \(3\) carry more representations on average. For each \(p>3\) in the small range, the condition \(3\mid N\) selects \(q\equiv-p\bmod 3\). By the \hyperref[proof-density-one-budget]{prime distribution estimate in Appendix A} at modulus \(3\), this leaves \((1+o(1))Y/(2L)\) choices in \(I-p\), uniformly since translating \(I\) costs \(O(H_0)\) integers. The term \(p=3\) contributes nothing to these totals. Thus one third of the even totals, up to \(o(1)\), carry half the representations up to \(o(1)\), and \(\mathbb E_e[g_N\mid 3\nmid N]=3/2+o(1)\).

By (C.1) and the formula for \(R_K\), \[\fitmath{Z_K-R_K=\tfrac12\mathbb E_e[(2-g_N)(e^{-xg_N}-e^{-2x})]+o_{\mathbb P}(1).}\] The integrand is nonnegative. Replacing \(2-z\) by \((2-z)_+=\max(2-z,0)\) gives a convex minorant of \((2-z)(e^{-xz}-e^{-2x})\) on \(z\ge0\). Its second derivative below \(2\) is \(x e^{-xz}(2+x(2-z))\), and its slope reaches zero at \(2\). Keep only \(3\nmid N\) and apply Jensen\textquotesingle s inequality there. The resulting lower bound is \(\tfrac12\cdot\tfrac23\cdot\tfrac12(e^{-3x/2}-e^{-2x})+o_{\mathbb P}(1)\), proving (C.4).

\section*{Lean formalization}\label{lean-formalization}

The package retains the three fixed-proportion declarations of \href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-03-000119&version=1}{Palomar v1} and adds four declarations for Theorems 1--4, including the relative Poisson law. Theorem 2 retains its Dirichlet GRH hypothesis. Appendix C lies outside the selection.

The \href{https://github.com/shaikidris/prime-shift-covering-palomar/tree/8e4bcf33e2ceeaeca43cfce263a0ab61868eca24}{Lean 4 source at commit 8e4bcf33e2} includes the statements in \texttt{Challenge.lean}, the proofs in \texttt{Solution.lean} and the selection in \texttt{comparator.json}. The formal proofs use a pinned GRH library for analytic inputs and follow a different route in places. The \href{https://github.com/shaikidris/prime-shift-covering-palomar/actions/runs/49329155634}{Linux verification run} passed. The author submitted this version to Palomar. Public registration was pending on 18 December 2026.

\section*{References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \protect\phantomsection\label{s-alpoge}{}L. Alpöge. Announcement of a Lean proof of the Riemann hypothesis and its Dirichlet analogue (2026). \href{https://alpo.ge/remark.pdf}{Author\textquotesingle s announcement}
\item
  \protect\phantomsection\label{s-bhp}{}R. C. Baker, G. Harman and J. Pintz. The difference between consecutive primes, II. \emph{Proc. London Math. Soc.} (3) \textbf{83} (2001), 532--562. \href{https://doi.org/10.1112/plms/83.3.532}{Article}
\item
  \protect\phantomsection\label{s-ford}{}K. Ford. Vinogradov\textquotesingle s integral and bounds for the Riemann zeta function. \emph{Proc. London Math. Soc.} (3) \textbf{85} (2002), 565--633, Theorem 1. \href{https://www.ford126.web.illinois.edu/wwwpapers/zetabd.pdf}{Author\textquotesingle s text} · \href{https://doi.org/10.1112/S0024611502013655}{Article}
\item
  \protect\phantomsection\label{s-cgl}{}B. Chen, V. Gupta and Y. C. Li. \emph{Large value estimates for Dirichlet polynomials with characters and zero density of Dirichlet \(L\)-functions.} arXiv:2507.08296v2 (2026), Corollary 1.4. \href{https://arxiv.org/html/2507.08296v2\#S1}{Corollary 1.4, version cited}
\item
  \protect\phantomsection\label{s-erdos}{}P. Erdős. Some results on additive number theory. \emph{Proc. Amer. Math. Soc.} \textbf{5} (1954), 847--853. \href{https://doi.org/10.1090/S0002-9939-1954-0064798-9}{Article}
\item
  \protect\phantomsection\label{s-fi}{}J. Friedlander and H. Iwaniec. \emph{Opera de Cribro.} American Mathematical Society Colloquium Publications \textbf{57}, American Mathematical Society (2010), Chapter 12. \href{https://doi.org/10.1090/coll/057}{Monograph}
\item
  \protect\phantomsection\label{s-funk}{}S. Funkhouser, D. A. Goldston, D. Sengupta and J. Sengupta. Prime difference champions. In \emph{Discrete Mathematics and Applications}, Springer Optimization and Its Applications \textbf{165} (2020), 207--236. \href{https://doi.org/10.1007/978-3-030-55857-4_9}{Chapter}
\item
  \protect\phantomsection\label{s-gor}{}O. Gorodetsky. The variance of integers without small prime factors in short intervals. \emph{Math. Z.} \textbf{308} (2024), article 59. \href{https://doi.org/10.1007/s00209-024-03601-w}{Article}
\item
  \protect\phantomsection\label{s-li}{}R. Li. \emph{The number of primes in short intervals and numerical calculations for Harman\textquotesingle s sieve.} arXiv:2308.04458v8 (2025). \href{https://arxiv.org/abs/2308.04458v8}{Version cited}
\item
  \protect\phantomsection\label{s-mv}{}H. L. Montgomery and R. C. Vaughan. \emph{Multiplicative Number Theory I. Classical Theory.} Cambridge Studies in Advanced Mathematics \textbf{97}, Cambridge University Press (2007), Chapter 13. \href{https://doi.org/10.1017/CBO9780511618314.015}{Conditional estimates}
\item
  \protect\phantomsection\label{s-ruzsa}{}I. Z. Ruzsa. On the additive completion of primes. \emph{Acta Arith.} \textbf{86} (1998), 269--275. \href{https://doi.org/10.4064/aa-86-3-269-275}{Article}
\item
  \protect\phantomsection\label{s-sutherland}{}A. V. Sutherland. \emph{Verification files for the Lean proof of the Riemann hypothesis}, 27 November 2026. \href{https://math.mit.edu/~drew/grh/}{Verification record}
\item
  \protect\phantomsection\label{s-tz}{}J. Thorner and A. Zaman. Refinements to the prime number theorem for arithmetic progressions. \emph{Math. Z.} \textbf{306} (2024), article 54. \href{https://doi.org/10.1007/s00209-023-03414-3}{Article} · \href{https://arxiv.org/pdf/2108.10878\#page=5}{Zero-free region (2.4)}
\item
  \protect\phantomsection\label{s-large-gaps}{}OpenAI. \emph{Positive lower density of large prime gaps.} Preprint, 25 September 2026, §§3--5. \href{https://github.com/openai/math/tree/main/preprints/Positive-lower-density-of-large-prime-gaps-September-25-2026}{Manuscript and source}
\item
  \protect\phantomsection\label{s-pps}{}A. Perelli, J. Pintz and S. Salerno. Bombieri\textquotesingle s theorem in short intervals. \emph{Annali della Scuola Normale Superiore di Pisa} (4) \textbf{11} (1984), 529--539. \href{https://www.numdam.org/item/ASNSP_1984_4_11_4_529_0/}{Article}
\item
  \protect\phantomsection\label{s-small-summands}{}I. A. Shaik. \emph{Goldbach representations with a summand at most \(X^{0.37+\varepsilon}\) for almost all even integers in \((X,X+X^{3/4}]\).} Version 1.1 (2026), Appendix A. \href{https://doi.org/10.5281/zenodo.24746794}{Archived manuscript}
\item
  \protect\phantomsection\label{s-gallagher-poisson}{}P. X. Gallagher. On the distribution of primes in short intervals. \emph{Mathematika} \textbf{23} (1976), 4--9. \href{https://doi.org/10.1112/S0025579300016442}{Article}
\item
  \protect\phantomsection\label{s-hi-short}{}M. N. Huxley and H. Iwaniec. Bombieri\textquotesingle s theorem in short intervals. \emph{Mathematika} \textbf{22} (1975), 188--194. \href{https://doi.org/10.1112/S0025579300006069}{Article}
\item
  \protect\phantomsection\label{s-li-short-bv}{}R. Li. \emph{Bombieri--Vinogradov theorem in shorter intervals.} Preprint, version 1 (2025), Theorem 1.1. \href{https://www.preprints.org/manuscript/202511.0089}{Version cited}
\item
  \protect\phantomsection\label{s-timofeev}{}N. M. Timofeev. Distribution in the mean of arithmetic functions in short intervals in progressions. \emph{Math. USSR-Izv.} \textbf{30} (1988), 315--335. \href{https://www.mathnet.ru/eng/im1297}{Article and statement for the von Mangoldt function}
\item
  \protect\phantomsection\label{s-gap-chains}{}K. Ford, J. Maynard and T. Tao. \emph{Chains of large gaps between primes.} \href{https://arxiv.org/abs/1511.04468}{Author manuscript, §1}
\item
  \protect\phantomsection\label{s-guth-maynard}{}L. Guth and J. Maynard. New large value estimates for Dirichlet polynomials. \emph{Annals of Mathematics} \textbf{203} (2026), 623--675, Theorem 1.1 and (1.1). \href{https://doi.org/10.4007/annals.2026.203.2.6}{Article} · \href{https://arxiv.org/html/2405.20552v2\#S1}{Theorem and classical estimates}
\item
  \protect\phantomsection\label{s-iwaniec-kowalski}{}H. Iwaniec and E. Kowalski. \emph{Analytic Number Theory.} American Mathematical Society Colloquium Publications \textbf{53} (2004), Theorem 5.3 and Proposition 5.4. \href{https://doi.org/10.1090/coll/053}{Monograph}
\item
  \protect\phantomsection\label{s-jutila}{}M. Jutila. On Linnik\textquotesingle s constant. \emph{Math. Scand.} \textbf{41} (1977), 45--62, Theorem 1, (1.7). \href{https://www.mscand.dk/article/download/11701/9717\#page=2}{Journal scan} · \href{https://doi.org/10.7146/math.scand.a-11701}{Article}
\end{enumerate}
\end{document}